\documentclass[11pt,reqno,letterpaper]{amsart}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{enumitem,booktabs,tabularx,array,longtable,xurl,needspace,float}
\usepackage[section]{placeins}
\usepackage[table]{xcolor}
\usepackage{tikz,tikz-cd}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing,fit}
\definecolor{Ink}{HTML}{20384A}
\definecolor{Teal}{HTML}{147D85}
\definecolor{Amber}{HTML}{926018}
\definecolor{Blue}{HTML}{285F91}
\definecolor{Purple}{HTML}{76528D}
\definecolor{Coral}{HTML}{B54640}
\definecolor{Pale}{HTML}{F0F5F6}
\usepackage[colorlinks=true,linkcolor=Blue,citecolor=Teal,urlcolor=Blue]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},bookmarksnumbered=true,pdfstartview=FitH}
\setlist{itemsep=3pt,topsep=5pt,leftmargin=2.2em}
\allowdisplaybreaks[2]
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{maintheorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\cP}{\mathcal P}
\newcommand{\law}{\mathcal L}

\DeclareMathOperator{\Cov}{Cov}

\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\conv}{conv}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\dom}{dom}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\cone}{cone}
\DeclareMathOperator{\diag}{diag}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\hypersetup{pdftitle={Time-homogeneous Bass martingales and Chachulska's classification problem in every dimension}}
\title{Time-homogeneous Bass martingales and Chachulska's classification problem in every dimension}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{15 December 2026}
\begin{document}
\begin{abstract}
We classify every finite-second-moment law for which the conditional expectation of the total sample variance, given the sample mean, is affine. A single sample size suffices. The regression forces exponential moments of every order and infinite divisibility. The Gaussian covariance annihilates the regression vector, and the L\'evy measure is supported on one explicitly determined sphere through the origin; it may have infinite activity. Equivalently, these are all natural exponential families with affine trace variance, with no assumption on their original natural parameter domain.

The same triplets classify all nondegenerate time-homogeneous square-integrable Bass martingales. We determine their state spaces, prove global strong existence for every square-integrable initial state, and give an intrinsic criterion in diffusion coordinates. Full state space or bounded volatility forces Gaussian convolution dynamics. Finite initial convex-conjugate entropy gives unique martingale Benamou--Brenier optimality against every square-integrable c\`adl\`ag competitor, with an exact deficit for its diffuse, singular continuous and jump parts. We characterize precisely when state square integrability makes this entropy automatic: the L\'evy measure is finite, its cone modulo the Gaussian directions is pointed and polyhedral, and every extreme ray has positive projected spectral mass. This includes every finite-spectrum model and broad classes of continuous or singular infinite spectra. Every infinite-activity model has superquadratic conjugate growth and admits a square-integrable initial law of infinite conjugate entropy.

For every spectrum and every square-integrable initial state, a uniformly integrable stopping-time embedding of a deterministic-time marginal has an exact affine-trace weighted duration. This determines the unique optimizer among all scalar changes of time, including initial laws with infinite conjugate entropy.

As a further consequence, we classify natural exponential families with affine diagonal variance in every dimension. Their L\'evy measures have at most $2^d-1$ nonzero atoms, determined by an explicit polynomial system. This resolves the higher-dimensional question posed by Chachulska and gives the complete solution of her three-dimensional example. More generally, affine covariance observations with a positive definite combination are classified by positive L\'evy measures on intersections of quadrics. Among all infinitely divisible laws, the joint moments through order $\max\{4,d\}$ determine every law with affine diagonal variance. Moment convergence to such a target through order $p=\max\{4,2\lceil d/2\rceil\}$ implies convergence in $W_p$. Both orders are sharp, the latter even for weak convergence. For simple real roots we also determine the optimal exponents relating $W_2$ to cumulant errors.
\end{abstract}
\maketitle

\section{Introduction}

The Bass construction represents a martingale by applying a time-dependent convex gradient to Brownian motion. Its endpoint calibration has been developed through martingale optimal transport and the Bass functional. We ask a structural question: which of these martingales can have an autonomous diffusion coefficient? The answer is a complete class of infinitely divisible distributions, characterized independently by a scalar conditional-moment regression.

For independent copies $Y_1,\ldots,Y_n$ of an $\R^d$-valued variable, write
\begin{equation}\label{eq:sample}
 \overline Y_n=\frac1n\sum_{j=1}^nY_j,
 \qquad S_n^2=\frac1{n-1}\sum_{j=1}^n|Y_j-\overline Y_n|^2.
\end{equation}
Thus $S_n^2$ is the unbiased estimator of the trace of the covariance matrix. The scalar regression considered here is
\begin{equation}\label{eq:regressionintro}
 \E[S_n^2\mid\overline Y_n]=k+2b\cdot\overline Y_n.
\end{equation}
We assume only $Y\in L^2$. In particular, existence of a moment-generating function and infinite divisibility are conclusions.

For $b\in\R^d$, define the compact sphere
\begin{equation}\label{eq:sphere}
 S_b=\{\theta:|\theta|^2=2b\cdot\theta\}
     =\{\theta:|\theta-b|=|b|\}.
\end{equation}
When $b=0$, this set consists of the origin. A positive measure on $S_b\setminus\{0\}$ can have infinite mass near zero while having a finite second moment.

\begin{maintheorem}[Affine conditional total variance]\label{thm:mainregression}
Let $Y\in L^2(\R^d)$ have full affine span. The following are equivalent.
\begin{enumerate}[label=(\roman*)]
\item For one integer $n\ge2$, the regression \eqref{eq:regressionintro} holds.
\item It holds for every integer $n\ge2$.
\item The law of $Y$ has cumulant
\begin{equation}\label{eq:LKintro}
 K(z)=\ell\cdot z+\tfrac12 z^{\mathsf T}Az+
 \int_{S_b\setminus\{0\}}
       (e^{\theta\cdot z}-1-\theta\cdot z)\,\tau(d\theta),
\end{equation}
where $A\succeq0$, $Ab=0$, $\int|\theta|^2\tau(d\theta)<\infty$, and
\begin{equation}\label{eq:spanintro}
 \ker A\cap\{u:u\cdot\theta=0\text{ for }\tau\text{-almost every }\theta\}
 =\{0\}.
\end{equation}
\end{enumerate}
The triplet $(\ell,A,\tau)$ is unique, $\ell=\E Y$, and
\begin{equation}\label{eq:kintro}
 k=\tr A+\int|\theta|^2\tau(d\theta)-2b\cdot\ell.
\end{equation}
Every real exponential moment is finite, and the law is infinitely divisible. Its associated L\'evy process $L$, started at zero, satisfies
\begin{equation}\label{eq:optionalintro}
 \tr[L]_t=2b\cdot L_t+kt\qquad(t\ge0)
\end{equation}
almost surely. Conversely, this pathwise identity for a square-integrable L\'evy process gives the same triplet and regression.
\end{maintheorem}

The case $b=0$ is Gaussian. In one dimension the non-Gaussian case is a shifted and rescaled Poisson law. In higher dimensions the sphere supports arbitrary positive measures, including infinite-activity measures. Thus the scalar regression permits substantially more geometry than a full matrix regression.

For a probability measure $\eta$ with a moment-generating function on a nonempty open set, the associated natural exponential family consists of its exponential tilts. If $K$ is the cumulant, its mean is $m=\nabla K(z)$ and its variance function is
\begin{equation}\label{eq:variancefunction}
 V(m)=D^2K((\nabla K)^{-1}(m)).
\end{equation}
Theorem~\ref{thm:mainregression} also classifies every such family satisfying
\begin{equation}\label{eq:affinetraceintro}
 \tr V(m)=k+2b\cdot m.
\end{equation}
Its natural parameter domain is automatically all of $\R^d$.

\begin{maintheorem}[Autonomous Bass representations]\label{thm:mainbass}
Let $f_t=\nabla v_t:\R^d\to D$ be smooth diffeomorphisms onto one open convex set, with positive definite Jacobians and
\[
 \partial_t f_t+\tfrac12\Delta f_t=0.
\]
The instantaneous covariance of $f_t(B_t)$ is time independent if and only if, after translating the Brownian coordinate and the origin of time,
\begin{equation}\label{eq:bassintro}
 f_t(z)=f(z-bt),\qquad f=\nabla K,
\end{equation}
where $K$ has the form \eqref{eq:LKintro}--\eqref{eq:spanintro}. Its symmetric positive diffusion matrix is the variance function $V$ in \eqref{eq:variancefunction}. In particular,
\[
 D=\operatorname{int}\dom K^*,\qquad
 \tr V(x)=k+2b\cdot x.
\]
For every $M_0\in L^2(D)$, the formula
\[
 M_t=f(f^{-1}(M_0)+W_t-bt)
\]
defines the unique global strong square-integrable solution of
$dM_t=V(M_t)\,dW_t$. If $D=\R^d$, or if $V$ is bounded, this process is exactly $M_t=M_0+AW_t$ with $A\succ0$.
\end{maintheorem}

The convex conjugate $u=K^*$ supplies an exact variational certificate when $\E u(M_0)<\infty$, without any inverse-coordinate moment assumption. Theorem~\ref{thm:cadlagoptimality} gives the complete deficit against every square-integrable c\`adl\`ag competitor; strict convexity controls both jumps and singular continuous brackets. The spectral criterion in Theorem~\ref{thm:mainentropy} determines exactly when this certificate applies to every square-integrable state law. A separate variational argument is essential because general Bass representations can fail to be stretched Brownian motions \cite{BHP}.

The smoothness and common-image conditions in Theorem~\ref{thm:mainbass} are automatic on the open time interval for every ordinary square-integrable Bass martingale with full-span terminal law, with no regularity assumption on its terminal potential or moment assumption on its latent law. Lemma~\ref{lem:automaticheat} proves this fact. Thus the theorem classifies the ordinary nondegenerate autonomous Bass processes themselves.

\begin{maintheorem}[Affine diagonal variance in every dimension]\label{thm:maindiagonal}
A full-span natural exponential family satisfies
\begin{equation}\label{eq:diagonalintro}
 \diag V(m)=c+Bm
\end{equation}
if and only if its cumulant, after a probability normalization, has the form
\begin{equation}\label{eq:finiteintro}
 K(z)=\delta\cdot z+\tfrac12z^{\mathsf T}Az+
       \sum_{\theta\in E_B\setminus\{0\}}\lambda_\theta
                      (e^{\theta\cdot z}-1),
\end{equation}
where
\[
 E_B=\{\theta\in\R^d:\theta_i^2=(B\theta)_i, 1\le i\le d\},
\]
$\lambda_\theta\ge0$, $A\succeq0$, and
\[
 BA=0,\qquad \diag A=c+B\delta,\qquad
 A+\sum_\theta\lambda_\theta\theta\theta^{\mathsf T}\succ0.
\]
The set $E_B$ has at most $2^d$ elements, including zero. Hence every family in this class is a Gaussian convolution with a compound Poisson law having at most $2^d-1$ nonzero jump directions. This bound is sharp. Its natural parameter domain is all of $\R^d$.
The associated autonomous Bass diffusion is the unique martingale Benamou--Brenier optimizer on every finite horizon for every square-integrable initial state law supported on its mean domain. No entropy or inverse-coordinate moment hypothesis is required.
\end{maintheorem}

Chachulska \cite[Section~5]{Chachulska} formulated the higher-dimensional affine diagonal problem after classifying the bivariate case. Theorem~\ref{thm:maindiagonal} gives a finite algebraic classification in every dimension. Section~\ref{sec:diagonal} also solves the specific three-dimensional system displayed in that paper.

\begin{maintheorem}[Automatic entropy and every-state optimality]\label{thm:mainentropy}
For a full-span triplet in Theorem~\ref{thm:mainbass}, let $P$ be the
orthogonal projection onto $(\ran A)^\perp$ and set
\[
 \mathcal C=\overline{\cone\{P\theta:\theta\in\supp\tau\}}.
\]
The following conditions are equivalent:
\begin{enumerate}[label=(\roman*)]
\item $\E K^*(X)<\infty$ for every square-integrable $D$-valued $X$;
\item $K^*(x)\le L(1+|x|^2)$ on $\overline D$ for some finite $L$;
\item $\tau$ has finite total mass, $\mathcal C$ is pointed and polyhedral,
and every extreme ray $r$ satisfies
$\tau\{\theta:P\theta\in r\setminus\{0\}\}>0$.
\end{enumerate}
Whenever these conditions hold, the autonomous process is the unique
optimizer between its endpoint laws on every finite horizon, from every
square-integrable initial state, among all square-integrable
c\`adl\`ag martingales. Its exact action deficit is
\eqref{eq:cadlagdeficit}.

In particular, for $b\ne0$ and $\ran A=b^\perp$, every finite spectral
measure is admissible, including continuous and singular measures.
For every infinite-activity spectrum,
\[
 \frac{K^*(\nabla K(-Rb))}{1+|\nabla K(-Rb)|^2}\longrightarrow\infty
 \qquad(R\longrightarrow\infty),
\]
so some square-integrable state laws have infinite conjugate entropy.
\end{maintheorem}

Section~\ref{sec:automaticentropy} proves the theorem. Its criterion is
necessary and sufficient for \emph{automatic conjugate integrability}.
The failure of that criterion leaves optimality for certain initial laws
outside the entropy argument; arbitrary-matrix-control optimality at all
such infinite-entropy starts remains open.

\begin{maintheorem}[Sharp moment orders for identification and convergence]
\label{thm:finitetest}
Let $X$ have a law in dimension $d$ with affine diagonal variance, as in Theorem~\ref{thm:maindiagonal}. The conclusions also hold for the possibly degenerate laws of Corollary~\ref{cor:diagonalregression}. Put
\[
 m_d=\max\{3,d\},\qquad n_d=\max\{4,d\},\qquad
 p_d=\max\{4,2\lceil d/2\rceil\}.
\]
By moments through order $r$ we mean all joint moments of total degree at most $r$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Among laws with affine diagonal variance, the moments of $X$ through order $m_d$ determine its law, even if the affine coefficients are unknown.
\item Among all infinitely divisible laws, the moments of $X$ through order $n_d$ determine its law.
\item If infinitely divisible laws have moments converging to those of $X$ through order $p_d$, then they converge to its law in Wasserstein distance $W_{p_d}$.
\end{enumerate}
All three orders are least possible uniformly over the indicated classes in each dimension. In \textup{(iii)} the order is necessary even for weak convergence.
\end{maintheorem}

The distinction between $n_d$ and $p_d$ for odd $d\ge5$ comes from a single mixed cumulant. A sequence of increasingly rare large jumps can change it by a fixed amount while preserving the limits of all lower moments. If all real roots of the spectral system are simple, Theorem~\ref{thm:sharpstability} gives sharp $W_2$ bounds in terms of the largest cumulant error. For $d\ge3$ the optimal exponent rises from $1/4$ at order $p_d$ to $1/2$ at order $p_d+2$.

\begin{table}[ht]
\centering\small
\begin{tabularx}{\textwidth}{@{}p{.27\textwidth}Xp{.16\textwidth}@{}}
\toprule
Input & Conclusion & Proof \\
\midrule
One scalar sample-variance regression & All exponential moments and the unique sphere-supported L\'evy triplet & Sections~\ref{sec:analytic}--\ref{sec:spectral}\\[3pt]
Affine trace variance on any natural domain & Infinite divisibility and automatic extension to $\R^d$ & Section~\ref{sec:nef}\\[3pt]
Autonomous Bass covariance & Complete positive-measure classification and explicit global strong dynamics & Section~\ref{sec:bass}\\[3pt]
Finite initial conjugate entropy & Unique optimality and the complete c\`adl\`ag action deficit without latent moments & Theorem~\ref{thm:cadlagoptimality}\\[3pt]
Finite spectral support & Unique optimality from every square-integrable state law & Corollary~\ref{cor:finiteoptimal}\\[3pt]
Gaussian quotient cone & Exact criterion for every $L^2$ state law to have finite conjugate entropy & Theorem~\ref{thm:automaticentropy}\\[3pt]
Infinite L\'evy activity & Universal superquadratic conjugate growth and an infinite-entropy $L^2$ start & Lemma~\ref{lem:infiniteactivitysuperquadratic}\\[3pt]
Any spectrum and $L^2$ start & Exact stopping-time invariant and unique optimal scalar clock & Section~\ref{sec:clockrigidity}\\[3pt]
Affine partial covariance observations & Complete positive-measure classification on intersections of quadrics & Section~\ref{sec:diagonal}\\[3pt]
Affine diagonal variance & At most $2^d-1$ Poisson directions in all dimensions & Section~\ref{sec:diagonal}\\[3pt]
Infinitely divisible laws & Sharp moment orders for identification and Wasserstein convergence to affine-diagonal laws & Section~\ref{sec:finitetest}\\
\bottomrule
\end{tabularx}
\caption{The main conclusions and their proof routes. The analytic extension is proved before the spectral representation is applied.}
\end{table}

\subsection{Relation to earlier work}
Laha and Lukacs initiated conditional-moment characterizations of the classical quadratic-variance families \cite{LahaLukacs}. Multivariate formulations often prescribe a matrix-valued regression. Letac \cite{Letac} classifies the stricter full-matrix affine-variance case, as recalled in \cite{Chachulska}. L\'opez Bl\'azquez and Pommeret \cite[Theorem~3.1]{LopezPommeret} obtain simple quadratic variance families from a matrix-valued conditional regression. Chachulska \cite{Chachulska} studies affine diagonal variance, which specifies every diagonal entry. Our initial assumption specifies their sum. The entire positive-measure class in Theorem~\ref{thm:mainregression} is needed for that weaker scalar datum.

Ben Arab, Masmoudi and Zribi \cite{BenArab2015}, and the primary thesis account \cite[Chapter~1]{BenArabThesis}, study identification from the trace of the covariance in natural parameters. Their identification theorems assume infinite divisibility and compare the trace functions of two families, with initial moment or support data. Here affine dependence on the mean forces infinite divisibility and determines the full class. The familiar L\'evy representation of the Hessian is a conclusion of the positive harmonic argument.

Bass's construction \cite{Bass} and the martingale Benamou--Brenier theory \cite{BBHK} provide the Brownian heat-gradient representation. Theorem~1.7 of \cite{BBHK} already establishes the exact restriction consistency of stretched Brownian interpolation. The September manuscript \cite{Ercan}, especially its common-potential and flow results in Sections~17--18, supplies the preceding endpoint-calibration programme. The focused flow paper \cite{FocusedBass} extends that programme and gives the heat-coordinate diffeomorphisms used here. The present classification concerns autonomous coefficients and their statistical content; its statements are proved directly.

Beiglb\"ock, Hasenbichler and Pammer \cite{BHP} show why a formal Bass representation needs a separate optimality argument. Theorems~\ref{thm:optimality} and~\ref{thm:cadlagoptimality} supply such an argument from the convex conjugate of the classified potential. Theorem~\ref{thm:automaticentropy} gives the exact spectral criterion under which its integrability is automatic for every square-integrable initial law. The geometric Bass theory \cite{GeometricBass} includes geometric Brownian motion and identifies its simultaneous arithmetic and geometric role. Our scalar autonomous classification recovers arithmetic and shifted geometric Brownian motion, while the multidimensional class contains nonproduct examples.

The scalar time-change question admits a complete answer for every initial law in $L^2(D)$. If a uniformly integrable stopped autonomous process reaches its deterministic-$T$ marginal at a stopping time $\tau$, then
\[
 \E\int_0^\tau\tr V(M_s)\,ds=T\E\tr V(M_0).
\]
Under the change of measure with density proportional to $\tr V(M_t)$, the clock has expectation $T$. A finite spectral mark turns this measure into a bounded Gaussian signal model. Its posterior information and likelihood entropy are fixed by the endpoint laws; together they establish clock integrability and the identity. Section~\ref{sec:clockrigidity} proves this statement and the resulting unique optimality of deterministic scalar time. Duncan's information identity \cite{Duncan} and the finite-entropy Girsanov identity \cite{Leonard} enter through direct stopped proofs. Proposition~\ref{prop:infiniteconjugateentropy} gives an explicit bounded initial law whose conjugate entropy is infinite.

\subsection{Notation}
All scalar products and square roots are Euclidean. Matrix inequalities use the Loewner order, and $\|\cdot\|_{\mathrm{HS}}$ denotes the Hilbert--Schmidt norm. For a convex function $v$, its convex conjugate is $v^*(x)=\sup_z\{x\cdot z-v(z)\}$. The heat semigroup is $P_tg(z)=\E g(z+W_t)$ for standard Brownian motion. An entire Laplace domain means finiteness of the real moment-generating function at every $z\in\R^d$; it is not an assumption about an initially chosen complex logarithm.

\section{A conditional regression forces the entire Laplace domain}\label{sec:analytic}

The extension of the parameter domain is needed before the global positive harmonic representation can be used. We prove it from finite second moments. The proof also explains why assuming an exponential moment at the outset would lose part of the theorem.

\begin{theorem}[Automatic exponential moments]\label{thm:analytic}
Let $Y\in L^2(\R^d)$ and suppose \eqref{eq:regressionintro} holds for one $n\ge2$. Then $\E e^{z\cdot Y}<\infty$ for every $z\in\R^d$, and its cumulant satisfies
\begin{equation}\label{eq:cumulantPDE}
 \Delta K-2b\cdot\nabla K=k
 \qquad\text{on }\R^d.
\end{equation}
Conversely, a probability law with local exponential moments whose cumulant satisfies this equation near zero satisfies the regression for every $n\ge2$.
\end{theorem}

\subsection{The characteristic-function equation}
Write $\varphi(t)=\E e^{it\cdot Y}$. Finite second moments give $\varphi\in C^2(\R^d)$. Since $\varphi(0)=1$, a $C^2$ logarithm $g=\log\varphi$, normalized by $g(0)=0$, exists on a ball about zero. For $S=\sum_{j=1}^nY_j$, independence and differentiation give
\begin{align}
 \E[S_n^2e^{it\cdot S}]&=-\varphi(t)^n\Delta g(t),\label{eq:characteristicvariance}\\
 \E[(k+2b\cdot\overline Y_n)e^{it\cdot S}]
 &=k\varphi(t)^n-2i\varphi(t)^{n-1}b\cdot\nabla\varphi(t).
\end{align}
For clarity, the numerator in the first identity is
\[
 \sum_j|Y_j|^2-\frac1n|S|^2.
\]
Its transform is $-n\varphi^{n-1}\Delta\varphi+n^{-1}\Delta(\varphi^n)$. Division by $n-1$ gives \eqref{eq:characteristicvariance}. Products of complex derivatives in this calculation are ordinary squares, not absolute squares. The regression therefore implies
\begin{equation}\label{eq:characteristicPDE}
 (\Delta-2ib\cdot\nabla)g=-k.
\end{equation}

\begin{lemma}[Local analyticity]\label{lem:localanalytic}
A $C^2$ solution of \eqref{eq:characteristicPDE} is real analytic near every interior point. Consequently $\varphi$ is real analytic near zero.
\end{lemma}
\begin{proof}
If $b=0$, subtract the particular solution $-k|t|^2/(2d)$, leaving a harmonic function. If $b\ne0$, put
\[
 g_p(t)=\frac{k\,b\cdot t}{2i|b|^2},\qquad
 h(t)=e^{-ib\cdot t}(g(t)-g_p(t)).
\]
Direct differentiation gives $(\Delta+|b|^2)h=0$. Hence the function
\[
 \widetilde h(t,s)=e^{|b|s}h(t)
\]
is harmonic in $d+1$ real variables. Its real and imaginary parts are real analytic, as follows by differentiating the Poisson formula on an interior ball. The same is true of $h$, $g$, and $e^g=\varphi$.
\end{proof}

\begin{lemma}[Analytic characteristic functions]\label{lem:analyticmoments}
If a characteristic function is real analytic near zero, the corresponding law has a nonzero exponential moment of $|Y|$.
\end{lemma}
\begin{proof}
Fix a coordinate and write $\psi(t)=\varphi(te_j)$. Analyticity gives constants $C,r>0$ such that
\[
 |\psi^{(2q)}(0)|\le C(2q)!r^{-2q}.
\]
For $q\ge1$, the nonnegative finite difference
\[
 F_q(t)=\E(2\sin(tY_j/2))^{2q}
 =(-1)^q\sum_{s=0}^{2q}(-1)^s\binom{2q}{s}\psi((q-s)t)
\]
satisfies $F_q(t)/t^{2q}\to(-1)^q\psi^{(2q)}(0)$ by Taylor's formula and the finite-difference identity. Fatou's lemma first gives finiteness of $\E|Y_j|^{2q}$. The bound $|2\sin(ty/2)/t|\le|y|$ then gives, by dominated convergence,
\[
 \E Y_j^{2q}=(-1)^q\psi^{(2q)}(0).
\]
For $0<\varepsilon<r$, monotone convergence in the hyperbolic-cosine series yields
\[
 \E\cosh(\varepsilon Y_j)
 =\sum_{q\ge0}\frac{\varepsilon^{2q}\E Y_j^{2q}}{(2q)!}<\infty.
\]
Since $e^{\varepsilon|y|}\le2\cosh(\varepsilon y)$, every coordinate has an exponential moment. Choose one sufficiently small $\varepsilon$ for all coordinates and apply H\"older's inequality to obtain
\[
 \E\exp\left(\frac\varepsilon d\sum_j|Y_j|\right)<\infty.\qedhere
\]
\end{proof}

\subsection{The equation under exponential tilting}
Let $\Theta$ be the interior of the Laplace domain. Lemma~\ref{lem:analyticmoments} shows that $0\in\Theta$. For $z\in\Theta$, the product Esscher tilt of $Y_1,\ldots,Y_n$ has density
\[
 \exp\{z\cdot S-nK(z)\}
\]
with respect to the original product law. This density depends only on the sum. The conditional regression is therefore unchanged, while the tilted variables remain independent copies. Taking its expectation gives
\[
 \tr D^2K(z)=k+2b\cdot\nabla K(z),
\]
because the unbiased sample variance has expectation equal to the total population variance. Thus \eqref{eq:cumulantPDE} holds throughout $\Theta$.

\subsection{Extension through a hypothetical finite boundary}
Suppose that $z_*\in\partial\Theta$ is finite. Since $\Theta$ is convex and contains zero, $tz_*\in\Theta$ for $0\le t<1$. Set $q(t)=\nabla K(tz_*)$. Convexity and \eqref{eq:cumulantPDE} give
\begin{align*}
 |q'(t)|
 &\le |z_*|\,\|D^2K(tz_*)\|_{\mathrm{op}}\\
 &\le |z_*|\,\tr D^2K(tz_*)
 \le |z_*|\bigl(|k|+2|b|\,|q(t)|\bigr).
\end{align*}
Gronwall's inequality bounds $q$ on $[0,1)$. Integration bounds $K(tz_*)$, and the equation bounds the trace Hessian. Consequently
\begin{equation}\label{eq:boundarymoment}
 \sup_{t<1}\E[(1+|Y|^2)e^{tz_*\cdot Y}]<\infty,
\end{equation}
since this expectation is
\[
 e^{K(tz_*)}\left(1+\tr D^2K(tz_*)+|q(t)|^2\right).
\]
Fatou's lemma gives a finite, positive normalizing constant $Z_*=\E e^{z_*\cdot Y}$ and a finite second moment under the boundary tilt
\[
 \eta_*(dy)=Z_*^{-1}e^{z_*\cdot y}\eta(dy).
\]
The product boundary tilt still depends only on the sum, so it preserves the same conditional regression. Lemmas~\ref{lem:localanalytic}--\ref{lem:analyticmoments} applied to this new probability law give exponential moments in a neighborhood of zero. Translating back, the original Laplace transform is finite in a neighborhood of $z_*$. This contradicts $z_*\in\partial\Theta$.

Every proper open convex subset of $\R^d$ containing zero has a finite boundary point. Hence $\Theta=\R^d$. This proves the forward implication in Theorem~\ref{thm:analytic}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.05,>=Latex]
 \fill[Pale] (0,0) ellipse (3.1 and 1.45);
 \draw[Ink,thick] (0,0) ellipse (3.1 and 1.45);
 \draw[->,gray] (-3.5,0)--(3.8,0) node[right] {$z_1$};
 \draw[->,gray] (0,-1.75)--(0,1.85) node[above] {$z_2$};
 \draw[Teal,thick,fill=Teal!8] (0,0) circle (.4);
 \draw[Teal,very thick,->] (0,0)--(2.9,0);
 \fill[Ink] (0,0) circle (2pt) node[below left] {$0$};
 \draw[Coral,thick,dashed,fill=Coral!7] (3.1,0) circle (.6);
 \fill[Coral] (3.1,0) circle (2.5pt) node[below right] {$z_*$};
 \node[Ink] at (-1.8,.85) {$\Theta$};
 \node[Teal,align=center] at (.9,-1.95) {bounded first and\\second tilted moments};
 \node[Coral,align=center] at (3.15,2.05) {boundary tilt gives\\an open neighborhood};
 \draw[Coral,->] (3.15,1.6)--(3.15,.65);
\end{tikzpicture}
\caption{The parameter-domain argument. Local characteristic-function analyticity provides the first neighborhood. The affine trace equation bounds moments along the segment to a finite boundary point. The boundary tilt retains the regression and supplies another open neighborhood, contradicting that boundary. The shape of $\Theta$ is schematic; its convexity is the only geometric input.}
\label{fig:continuation}
\end{figure}

\subsection{The converse}
If local exponential moments exist and \eqref{eq:cumulantPDE} holds near zero, differentiation of the Laplace transform gives
\[
 \E[(S_n^2-k-2b\cdot\overline Y_n)e^{z\cdot S}]=0
\]
for every sufficiently small $z$. The signed measure
\[
 H\longmapsto\E[(S_n^2-k-2b\cdot\overline Y_n)\mathbf1_{\{S\in H\}}]
\]
has exponential moments near zero. Uniqueness of the Laplace transform makes it zero, which is the conditional regression. This completes Theorem~\ref{thm:analytic} for every sample size.

\section{Positive harmonic Hessians and their spectral measures}\label{sec:spectral}

The cumulant equation is linear. Convexity turns it into a positive representation theorem. We give the representation argument explicitly, including the uniqueness and the possible accumulation of spectral mass at zero.

\begin{lemma}[Positive harmonic functions with constant drift]\label{lem:harmonic}
Every nonnegative solution of
\[
 (\Delta-2b\cdot\nabla)h=0\quad\text{on }\R^d
\]
has a unique representation
\begin{equation}\label{eq:harmonicrepresentation}
 h(z)=\int_{S_b}e^{\theta\cdot z}\lambda(d\theta)
\end{equation}
by a finite positive measure. Its total mass is $h(0)$.
\end{lemma}
\begin{proof}
A nonzero solution is positive by the strong maximum principle. Let $\mathcal K$ be the convex set of nonnegative solutions normalized by $h(0)=1$, with the topology of local uniform convergence. Harnack's inequality and interior elliptic estimates give uniform bounds and equicontinuity on each compact set. They also give the derivative bounds needed to pass the equation to a local uniform limit. Thus $\mathcal K$ is compact in a metrizable locally convex function space.

If $h$ is extreme in $\mathcal K$, every nonnegative harmonic function $g\le Ch$ is a scalar multiple of $h$: normalize $g$ and $Ch-g$ at zero and use extremality. For a fixed translation $a$, the translation-invariant Harnack inequality gives
\[
 h(z+a)\le C_a h(z)\qquad(z\in\R^d),
\]
with a constant independent of $z$. Therefore an extreme point satisfies $h(z+a)=h(a)h(z)$. Continuity gives $h(z)=e^{\theta\cdot z}$, and the differential equation then gives $\theta\in S_b$.

By Krein--Milman, every element of $\mathcal K$ is a local uniform limit of finite convex combinations of these exponentials. Their probability measures live on the compact set $S_b$. A weakly convergent subsequence yields \eqref{eq:harmonicrepresentation}. If two finite signed measures on $S_b$ have the same transform, differentiation at zero gives the same polynomial moments. Stone--Weierstrass then makes the measures equal. This proves uniqueness and also the asserted normalization.
\end{proof}

\begin{theorem}[Convex solutions of the drift equation]\label{thm:spectral}
Let $v:\R^d\to\R$ be smooth and convex, and suppose
\begin{equation}\label{eq:potentialPDE}
 \Delta v-2b\cdot\nabla v=k.
\end{equation}
Then
\begin{equation}\label{eq:spectralpotential}
 v(z)=c+\ell\cdot z+\tfrac12z^{\mathsf T}Az+
 \int_{S_b\setminus\{0\}}
        (e^{\theta\cdot z}-1-\theta\cdot z)\tau(d\theta),
\end{equation}
with $A\succeq0$, $Ab=0$, and $\int|\theta|^2\tau(d\theta)<\infty$. The data are unique. Conversely every such potential solves \eqref{eq:potentialPDE}, with $k$ given by \eqref{eq:kintro}. Its Hessian is positive definite exactly when \eqref{eq:spanintro} holds.
\end{theorem}
\begin{proof}
Put $H=D^2v\succeq0$. Differentiating \eqref{eq:potentialPDE} twice shows that every entry of $H$ is harmonic for $\Delta-2b\cdot\nabla$. For each $u$, apply Lemma~\ref{lem:harmonic} to $u^{\mathsf T}Hu$. Polarization and uniqueness give a symmetric matrix-valued measure $M$ such that
\begin{equation}\label{eq:matrixspectral}
 H(z)=\int_{S_b}e^{\theta\cdot z}M(d\theta),
 \qquad M(E)\succeq0\quad\text{for every Borel }E.
\end{equation}
To make the positivity step precise, construct the diagonal entries of $M$ from the representing measures of $H_{ii}$ and construct the off-diagonal entries by polarization using $e_i+e_j$. For rational $u$, uniqueness identifies $u^{\mathsf T}Mu$ with the positive representing measure of $u^{\mathsf T}Hu$. Density of rational vectors proves positivity for every real $u$.

Set $\lambda=\tr M$. There is a measurable matrix $C(\theta)\succeq0$ with $\tr C=1$ almost everywhere such that $M=C\lambda$. The compatibility identities for a Hessian are
\[
 \partial_kH_{ij}=\partial_jH_{ik}.
\]
The spectral set is compact, so differentiation under \eqref{eq:matrixspectral} and uniqueness of Laplace transforms give
\begin{equation}\label{eq:rankonecompatibility}
 \theta_kC_{ij}(\theta)=\theta_jC_{ik}(\theta)
 \qquad\text{for every }i,j,k
\end{equation}
outside a single null set. At every nonzero $\theta$, each row of $C$ is proportional to $\theta$. Symmetry and trace one therefore force
\[
 C(\theta)=\frac{\theta\theta^{\mathsf T}}{|\theta|^2}.
\]
Writing $A=M(\{0\})$ and $\tau(d\theta)=|\theta|^{-2}\lambda(d\theta)$ away from zero, we obtain
\begin{equation}\label{eq:spectralhessian}
 H(z)=A+\int e^{\theta\cdot z}\theta\theta^{\mathsf T}\tau(d\theta).
\end{equation}
The finiteness of $\lambda$ is exactly $\int|\theta|^2\tau(d\theta)<\infty$.

On each compact set of $z$, Taylor's formula bounds
\[
 |e^{\theta\cdot z}-1-\theta\cdot z|\le C|\theta|^2.
\]
Thus the compensated integral in \eqref{eq:spectralpotential} is finite. Its gradient and all its higher derivatives are locally dominated by a constant times $|\theta|^2$, because $S_b$ is bounded. Integrating \eqref{eq:spectralhessian} twice proves \eqref{eq:spectralpotential}, with $c=v(0)$ and $\ell=\nabla v(0)$.

The gradient form of \eqref{eq:potentialPDE} is
\[
 \Delta\nabla v=2D^2v\,b.
\]
Substitution of the representation cancels the integral terms by $|\theta|^2=2b\cdot\theta$, leaving $Ab=0$. Evaluation at zero gives \eqref{eq:kintro}. Conversely these calculations prove the equation for every potential of the stated form. In \eqref{eq:spectralhessian}, every integrand is positive semidefinite and its scalar exponential is strictly positive. Its nullspace is consequently independent of $z$ and is precisely the intersection in \eqref{eq:spanintro}. Finally, uniqueness follows from Lemma~\ref{lem:harmonic} and the matrix polarization.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.55,>=Latex]
 \draw[->,gray] (-.45,0)--(2.5,0) node[right] {$\theta_1$};
 \draw[->,gray] (0,-1.35)--(0,1.45) node[above] {$\theta_2$};
 \draw[Teal,very thick] (1,0) circle (1);
 \fill[Ink] (0,0) circle (1.7pt) node[below left] {$0$};
 \fill[Ink] (1,0) circle (1.7pt) node[below] {$b=(1,0)$};
 \draw[Blue,thick,->] (0,0)--(2,0);
 \draw[Blue,thick,->] (0,0)--(1,1);
 \draw[Blue,thick,->] (0,0)--(1,-1);
 \fill[Coral] (2,0) circle (2pt) node[above right] {$(2,0)$};
 \fill[Coral] (1,1) circle (2pt) node[above right] {$(1,1)$};
 \fill[Coral] (1,-1) circle (2pt) node[below right] {$(1,-1)$};
 \draw[Purple,dashed,very thick] (0,-1.1)--(0,1.1);
 \node[Purple,align=center] at (-1.2,.65) {Gaussian\\directions\\lie in $b^\perp$};
 \node[Teal,align=left] at (3.2,.65) {$|\theta|^2=2b\cdot\theta$\\$\tau$ may accumulate at $0$};
\end{tikzpicture}
\caption{The spectral constraint in dimension two. The three marked frequencies produce the explicit nonlinear cone diffusion in Section~\ref{sec:examples}. The Gaussian matrix annihilates $b$. Positive spectral mass can accumulate at the origin subject only to its second-moment condition.}
\label{fig:spectral}
\end{figure}

\section{Natural exponential families and L\'evy processes}\label{sec:nef}

\subsection{From the regression to infinite divisibility}
Theorem~\ref{thm:analytic} gives the entire cumulant and its drift equation. Its Hessian is the covariance of the exponential tilt, hence is positive semidefinite. Full affine span makes it positive definite. Theorem~\ref{thm:spectral} therefore gives \eqref{eq:LKintro}. This is a L\'evy--Khintchine cumulant: the spectral measure is a L\'evy measure, because it has bounded support and finite second moment. Compensating all jumps is legitimate; outside the unit ball the measure has finite mass and a finite first moment. The standard L\'evy--Khintchine theorem \cite{Sato} gives an infinitely divisible law with this cumulant.

Conversely the same formula defines an infinitely divisible law. Bounded support of the L\'evy measure gives every real exponential moment. Differentiation proves the drift equation, and Theorem~\ref{thm:analytic} gives the regression for every sample size. This proves the statistical equivalences in Theorem~\ref{thm:mainregression}.

\begin{corollary}[No restriction on the original natural domain]\label{cor:nef}
Let a full-span natural exponential family be generated by a positive Radon measure whose Laplace transform is finite on a nonempty open set. If its variance function has affine trace \eqref{eq:affinetraceintro}, its natural parameter domain is all of $\R^d$, and every probability member has the representation \eqref{eq:LKintro} after normalization at its parameter origin.
\end{corollary}
\begin{proof}
Choose an interior parameter and tilt to a probability law. The affine trace equation becomes \eqref{eq:cumulantPDE} on a neighborhood of zero. The converse in Theorem~\ref{thm:analytic} gives the regression. Its forward implication then extends the Laplace domain to all of $\R^d$, where Theorem~\ref{thm:spectral} applies.
\end{proof}

Exponential tilting multiplies the L\'evy measure by $e^{z\cdot\theta}$ and retains the same Gaussian matrix. The drift changes with the normalization. The sphere and the vector $b$ remain fixed, because the affine trace equation is written in the physical mean coordinate.

\subsection{The optional quadratic variation}
Let $L$ be the square-integrable L\'evy process associated with \eqref{eq:LKintro}, with $L_0=0$ and $\E L_t=t\ell$. Its Gaussian covariance is $A$ and its L\'evy measure is $\tau$. Since $Ab=0$, the Gaussian component has zero projection on $b$. Moreover,
\[
 \int|b\cdot\theta|\tau(d\theta)
 =\tfrac12\int|\theta|^2\tau(d\theta)<\infty.
\]
The projection of the jump component on $b$ therefore has finite variation, even when the full vector jump process has infinite variation. The L\'evy--It\^o decomposition gives
\begin{align*}
 2b\cdot L_t
 &=2t\,b\cdot\ell+
   \sum_{s\le t}|\Delta L_s|^2
      -t\int|\theta|^2\tau(d\theta),\\
 \tr[L]_t&=t\tr A+\sum_{s\le t}|\Delta L_s|^2.
\end{align*}
Their difference is exactly \eqref{eq:optionalintro}.

Conversely, suppose a square-integrable L\'evy process satisfies \eqref{eq:optionalintro}. At each jump,
\[
 |\Delta L_t|^2=2b\cdot\Delta L_t,
\]
so its L\'evy measure is supported on $S_b\setminus\{0\}$. The left side has finite variation, and comparison of continuous martingale parts gives $b^{\mathsf T}Ab=0$, hence $Ab=0$. Taking expectations gives \eqref{eq:kintro}. The square-integrable L\'evy--Khintchine formula then gives \eqref{eq:LKintro}, completing the proof of Theorem~\ref{thm:mainregression}.

\subsection{Intrinsic dimension and weighted variance}
Full ambient affine span is unnecessary for the classification. Let $E$ be the span of the centered support and use orthonormal coordinates on $E$. The preceding arguments apply there. The Gaussian covariance and L\'evy measure are supported on $E$, and the spanning condition is imposed in that space. A normal component of $b$ contributes a constant to the regression and is absorbed in $k$. The zero-dimensional case is a point mass.

For a positive definite matrix $Q$, the same result applies to the total sample variance measured by $|x|_Q^2=x^{\mathsf T}Qx$. Apply Theorem~\ref{thm:mainregression} to $Q^{1/2}Y$. The sphere becomes the compact ellipsoid
\[
 \theta^{\mathsf T}Q\theta=2b\cdot\theta,
\]
the cumulant equation becomes $\tr(QD^2K)-2b\cdot\nabla K=k$, and the variance identity is $\tr(QV(m))=k+2b\cdot m$. The Gaussian constraint remains $Ab=0$.

\section{Classification of time-homogeneous Bass diffusions}\label{sec:bass}

We now prove Theorem~\ref{thm:mainbass} and determine the geometry of every resulting diffusion. The covariance matrix of the process is the square of its symmetric positive diffusion matrix. This distinction is essential in the affine trace identity.

\begin{lemma}[Automatic interior heat coordinates]\label{lem:automaticheat}
Let $B_t=Z+W_t$ for an arbitrary initial law of $Z$, independent of Brownian increments. Let $\psi$ be a proper lower semicontinuous convex function, initially allowed to take the value $+\infty$, and suppose $Y=\nabla\psi(B_T)$ is defined almost surely and is square integrable with full affine span. Then $\psi$ is finite on $\R^d$, and, for $0<t<T$,
\[
 f_t=\nabla P_{T-t}\psi=P_{T-t}\nabla\psi
\]
is smooth on all of $\R^d$, has positive definite Jacobian, and is a diffeomorphism onto
\[
 D=\operatorname{int}\overline{\conv}(\supp\law(Y)),
\]
independently of $t$. The maps satisfy the backward heat equation. Consequently every ordinary square-integrable Bass martingale with full-span terminal law has the interior regularity used in Theorem~\ref{thm:mainbass}.
\end{lemma}
\begin{proof}
The law of $B_T$ has an everywhere positive density. Hence $\dom\psi$ has full Lebesgue measure. A convex set of full measure has interior $\R^d$, so $\psi$ is finite everywhere. By Fubini there is a point $z_0$ such that $\nabla\psi\in L^2(\gamma_T(\,\cdot-z_0))$. If $s<T$, the density ratio
\[
 \frac{\varphi_s(y-z)}{\varphi_T(y-z_0)}
\]
is bounded as a function of $y$, for every fixed $z$. The same holds with any fixed polynomial in $y$ in the numerator, locally uniformly when $(s,z)$ stays in a compact subset of $(0,T)\times\R^d$. This proves the required integrability and domination for every derivative of the smaller-time Gaussian convolution.

Choose a subgradient $p_0$ of $\psi$ at zero. Convexity bounds $\psi$ from below by $\psi(0)+p_0\cdot y$ and, at differentiability points $y$, bounds it from above by $\psi(0)+y\cdot\nabla\psi(y)$. Thus $P_s\psi$ is finite for $s<T$. Differentiation under the integral gives the stated smooth gradient maps and the heat equation.

The distributional Hessian of $\psi$ is a positive semidefinite matrix-valued measure. If $e^{\mathsf T}D^2P_s\psi(z)e=0$ for a nonzero $e$, positivity of the Gaussian kernel forces $\partial_{ee}\psi=0$ as a measure. The matrix Cauchy--Schwarz inequality then gives $\partial_{ie}\psi=0$ for every $i$. Hence $e\cdot\nabla\psi$ is constant almost everywhere. Its image law would lie in a hyperplane, contrary to full span. This proves positive definiteness.

It remains to check the common image. For each direction $u$, the quotients
\[
 \frac{\psi(y+ru)-\psi(y)}r
\]
increase to $\psi^\infty(u)$ as $r\to\infty$ and are bounded below, for $r\ge1$, by an integrable supporting directional derivative under the smaller Gaussian. Monotone convergence after subtracting that lower bound gives
\[
 (P_s\psi)^\infty(u)=\psi^\infty(u).
\]
Thus the closures of the conjugate domains agree. For a finite convex function, the closure of its conjugate domain is the closed convex hull of its essential gradient range. Since the source density is positive everywhere, this is exactly $\overline{\conv}(\supp\law(Y))$. Lemma~\ref{lem:image}, applied to $P_s\psi$, identifies the common gradient image with its interior.
\end{proof}

When the coefficient of this ordinary Bass martingale is autonomous, the classification obtained on $(0,T)$ extends to both endpoints by continuity of the Brownian coordinate and the $L^2$ martingale limit. No regularity at the terminal map is imposed separately.

\subsection{Stationarity forces translation in the Brownian coordinate}
Let $f_t$ be as in Theorem~\ref{thm:mainbass}, and let $F_t=f_t^{-1}$. The symmetric positive diffusion matrix is
\begin{equation}\label{eq:localcoefficient}
 \sigma_t(x)=Df_t(F_t(x)),
 \qquad a_t(x)=\sigma_t(x)^2.
\end{equation}
If $a_t$ is time independent, uniqueness of its positive square root makes $\sigma_t$ time independent. Therefore
\[
 DF_t(x)=\sigma_t(x)^{-1}
\]
does not depend on $t$. Connectedness of $D$ gives $F_t=F_0+c(t)$, after shifting the time origin to an interior time. Consequently
\[
 f_t(z)=f(z-c(t)),\qquad f=f_0.
\]
Substituting into the backward heat equation gives
\[
 \Delta f(y)=2Df(y)c'(t).
\]
Invertibility of $Df(y)$ makes $c'(t)=b$ constant. Since $f=\nabla v$, integration in space yields
\begin{equation}\label{eq:stationaryPDE}
 \Delta v-2b\cdot\nabla v=k.
\end{equation}
Theorem~\ref{thm:spectral} now gives the complete representation. An additive constant in $v$ has no effect, so we set $v(0)=0$ and write it as the cumulant $K$.

Conversely, for any data in Theorem~\ref{thm:spectral} satisfying the spanning condition, let $f=\nabla K$. The gradient form of \eqref{eq:stationaryPDE} shows that $f_t(z)=f(z-bt)$ solves the backward heat equation. Its inverse is $F_t(x)=F(x)+bt$, and
\[
 Df_t(F_t(x))=Df(F(x))
\]
is time independent. Positive definiteness makes $f$ injective and a local diffeomorphism. The next lemma determines its complete image.

\begin{lemma}[The image of the mean map]\label{lem:image}
For a finite smooth convex function $v$ on $\R^d$ with positive definite Hessian, $\nabla v$ is a diffeomorphism onto $\operatorname{int}\dom v^*$.
\end{lemma}
\begin{proof}
Strict monotonicity gives injectivity. The inverse function theorem makes the gradient image open, and Fenchel equality puts it in $\dom v^*$. Conversely, if $x\in\operatorname{int}\dom v^*$, choose $\varepsilon>0$ such that the closed ball of radius $\varepsilon$ about $x$ lies in that interior. The convex function $v^*$ is bounded above on this compact ball. Fenchel's inequality gives
\[
 v(z)-x\cdot z\ge\varepsilon|z|-C.
\]
The left side therefore has a minimizer. Its first-order equation is $\nabla v(z)=x$, and strict convexity makes the solution unique. The inverse function theorem gives the smooth inverse on the entire image.
\end{proof}

\subsection{Global strong existence and inaccessible boundary}
Write $D=\nabla K(\R^d)$ and $F=(\nabla K)^{-1}$. Formula \eqref{eq:spectralhessian} gives
\begin{equation}\label{eq:affinetracecoefficient}
 \tr\sigma(x)=k+2b\cdot x,
 \qquad \sigma(x)=D^2K(F(x))\succ0.
\end{equation}
Hence
\begin{equation}\label{eq:lineargrowth}
 \|\sigma(x)\|_{\mathrm{HS}}
 \le\tr\sigma(x)\le |k|+2|b||x|.
\end{equation}
For any initial state in $D$, the explicit formula
\begin{equation}\label{eq:globalSDE}
 M_t=\nabla K(F(M_0)+W_t-bt)
\end{equation}
stays in $D$ at every finite time. It\^o's formula and the backward heat equation give $dM_t=\sigma(M_t)dW_t$. The coefficient is smooth and locally Lipschitz on $D$. Localization, \eqref{eq:lineargrowth}, and Gronwall give
\[
 \E\sup_{t\le T}|M_t|^2\le C_T(1+\E|M_0|^2).
\]
Thus the solution is square integrable and is a true martingale on each finite horizon. Local pathwise uniqueness and the explicit global solution give global strong uniqueness.

If $x_n\to x\in\partial D$ with $x_n\in D$, then $|F(x_n)|\to\infty$. Otherwise a bounded subsequence of inverse coordinates would converge to a finite $z$, and continuity would put the boundary point at $\nabla K(z)\in D$. This is impossible. Formula~\eqref{eq:globalSDE} consequently proves that the finite boundary cannot be reached in finite time.

The same coordinates give the transition kernel without solving a forward equation.
\begin{corollary}[Transition density]\label{cor:transition}
For $t>0$ and $x,y\in D$, the transition density with respect to Lebesgue measure is
\begin{equation}\label{eq:transition}
 p_t(x,y)=\frac{\exp\!\left(-|F(y)-F(x)+bt|^2/(2t)\right)}
 {(2\pi t)^{d/2}\det\sigma(y)}.
\end{equation}
In particular, every positive-time transition has full support $D$ and a smooth positive density.
\end{corollary}
\begin{proof}
Conditional on $M_0=x$, the inverse coordinate $F(M_t)$ has law $N(F(x)-bt,tI)$. The Jacobian of the change of variables $y\mapsto F(y)$ is $\det DF(y)=1/\det\sigma(y)$. Substitution gives \eqref{eq:transition}.
\end{proof}

\begin{corollary}[Full-space and bounded-volatility rigidity]\label{cor:rigidity}
If $D=\R^d$, or if $\sup_D\|\sigma\|<\infty$, then $b=0$, $\tau=0$, $A\succ0$, and
\[
 M_t=M_0+AW_t.
\]
The initial law is arbitrary. The increments are independent and Gaussian.
\end{corollary}
\begin{proof}
If $b\ne0$, positivity in \eqref{eq:affinetracecoefficient} traps $D$ in the proper halfspace $k+2b\cdot x>0$. Thus full state space forces $b=0$, for which $S_b=\{0\}$ and the L\'evy measure vanishes.

If $\sigma$ is bounded, $D^2K(z)$ is bounded on $\R^d$. A nonzero spectral measure has positive mass in a neighborhood of some nonzero frequency. Choose $u$ and $\varepsilon>0$ so that $u\cdot\theta\ge\varepsilon$ on a positive-measure portion of that neighborhood. Formula~\eqref{eq:spectralhessian} then makes $\tr D^2K(ru)$ grow at least exponentially as $r\to\infty$. This contradiction shows $\tau=0$. Positive definiteness gives $A\succ0$, and $Ab=0$ gives $b=0$.
\end{proof}

In particular, a Bass transport gradient which is globally Lipschitz, as in the uniformly log-concave-target regime of \cite{FocusedBass}, can produce an autonomous coefficient only in the Gaussian convolution case.

\subsection{An intrinsic criterion in diffusion coordinates}
\begin{theorem}\label{thm:intrinsic}
Let $D\subset\R^d$ be open and convex, and let $\sigma:D\to\mathbb S^d_{++}$ be smooth. It is the symmetric diffusion matrix of a smooth nondegenerate autonomous Bass representation if and only if
\begin{enumerate}[label=(\roman*)]
\item $\sigma^{-1}=D^2u$ for a smooth strictly convex $u$, with $\nabla u:D\to\R^d$ a diffeomorphism;
\item $\tr\sigma(x)=k+2b\cdot x$ for constants $k,b$.
\end{enumerate}
The local integrability condition in (i) is exactly
\begin{equation}\label{eq:intrinsiccurl}
 \partial_k(\sigma^{-1})_{ij}=\partial_j(\sigma^{-1})_{ik}
 \qquad(1\le i,j,k\le d),
\end{equation}
together with the stated global range condition.
\end{theorem}
\begin{proof}
For a Bass representation, take $u=K^*$. Then $D^2u(x)=\sigma(x)^{-1}$, and the preceding classification gives (ii). Conversely, let $K=u^*$, so $\nabla K$ is the inverse of $\nabla u$ and
\[
 D^2K(z)=\sigma(\nabla K(z)).
\]
Condition (ii) gives \eqref{eq:stationaryPDE}, which constructs the autonomous heat-gradient representation. On the convex domain $D$, the identities \eqref{eq:intrinsiccurl} allow one to integrate each closed row of $\sigma^{-1}$. Symmetry then allows integration of the resulting vector field to the potential $u$. Positive definiteness gives strict convexity.
\end{proof}

For a diffusion presented through its instantaneous covariance $a$, this criterion uses $\sigma=a^{1/2}$. An affine trace of $a$ itself is a different condition.

\section{Exact state-space geometry}\label{sec:geometry}

The Legendre image in Theorem~\ref{thm:mainbass} has a direct description in terms of the spectral measure. This description also separates finite and infinite spectral first moments without assigning a value to a divergent vector integral.

\begin{proposition}\label{prop:recession}
For the potential \eqref{eq:LKintro}, define
\[
 K^\infty(u)=\lim_{r\to\infty}\frac{K(ru)-K(0)}r.
\]
This limit is infinite if $Au\ne0$ or if $\tau\{\theta:\theta\cdot u>0\}>0$. In all other cases,
\begin{equation}\label{eq:recession}
 K^\infty(u)=\ell\cdot u+\int(-\theta\cdot u)\tau(d\theta),
\end{equation}
where the integral is allowed to be infinite. The closed state space is
\begin{equation}\label{eq:closedimage}
 \overline D=\{x:x\cdot u\le K^\infty(u)\text{ for every }u\in\R^d\}.
\end{equation}
If $\int|\theta|\tau(d\theta)<\infty$ and $m_\tau=\int\theta\tau(d\theta)$, then
\begin{equation}\label{eq:coneimage}
 \overline D=\ell-m_\tau+
 \overline{\ran A+\cone(\supp\tau)},\qquad D=\operatorname{int}\overline D.
\end{equation}
\end{proposition}
\begin{proof}
The quadratic term divided by $r$ diverges precisely when $Au\ne0$. A set of positive measure on which $\theta\cdot u\ge\varepsilon>0$ produces exponential divergence. In the remaining case put $a=-\theta\cdot u\ge0$. Then
\[
 \frac{e^{-ra}-1+ra}{r}
 =a-\frac{1-e^{-ra}}r\uparrow a.
\]
Monotone convergence proves \eqref{eq:recession}. The recession function of a finite convex function is the support function of the closure of the domain of its conjugate, by Fenchel duality. Lemma~\ref{lem:image} therefore gives \eqref{eq:closedimage}. With a finite first spectral moment, its finite inequalities are exactly the polar inequalities for the cone $\ran A+\cone(\supp\tau)$ translated by $\ell-m_\tau$. The bipolar theorem gives \eqref{eq:coneimage}.
\end{proof}

For a finite spectral measure supported on finitely many frequencies, the cone in \eqref{eq:coneimage} is polyhedral and closed after adding $\ran A$. For infinite activity, the recession formula remains valid even when compensation changes the finite boundary geometry.

\section{Optimality and the complete action deficit}\label{sec:optimality}

Let $M$ be the autonomous diffusion classified above, set $u=K^*$, and normalize $K(0)=0$. Fenchel's inequality gives $u\ge0$. For a square-integrable continuous martingale $N$ with absolutely continuous bracket $d[N]_t=a_tdt$, its martingale Benamou--Brenier action over $[0,T]$ is
\begin{equation}\label{eq:action}
 J(N)=\E\int_0^T\tr\sqrt{a_t}\,dt.
\end{equation}
It is finite by Cauchy--Schwarz and the martingale isometry.

\begin{theorem}[Entropy-integrable starts]\label{thm:optimality}
Suppose $M_0\in L^2(D)$ and $\E u(M_0)<\infty$. For every $T>0$, $\E u(M_T)<\infty$, and $M$ is the unique optimizer of \eqref{eq:action} among martingales with its two endpoint laws. No moment condition is imposed on $F(M_0)$.

For every competing martingale $N$ with those endpoints,
\begin{equation}\label{eq:actiondeficit}
 J(M)-J(N)=\frac12\E\int_0^T
 \left\|\sigma(N_t)^{-1/2}a_t^{1/2}
                  -\sigma(N_t)^{1/2}\right\|_{\mathrm{HS}}^2dt.
\end{equation}
Moreover,
\begin{align}
 J(M)&=T(k+2b\cdot\E M_0),\label{eq:optimalaction}\\
 \E u(M_T)-\E u(M_0)&=\tfrac T2(k+2b\cdot\E M_0).
 \label{eq:entropygrowth}
\end{align}
\end{theorem}
\begin{proof}
The inverse-Hessian identity $D^2u=\sigma^{-1}$ makes the It\^o drift of $u(M)$ equal to
\[
 \tfrac12\tr(D^2u(M_t)\sigma(M_t)^2)
 =\tfrac12\tr\sigma(M_t)
 =\tfrac12(k+2b\cdot M_t).
\]
Stop in an increasing sequence of compact subsets of $D$ and also localize the stochastic integral. The nonnegative drift has uniformly bounded expectation by the square-integrable maximal bound following \eqref{eq:lineargrowth}. Since $u\ge0$, Fatou's lemma gives $\E u(M_T)<\infty$.

Conditional Jensen gives
\begin{equation}\label{eq:classD}
 0\le u(M_\rho)\le\E[u(M_T)\mid\mathcal F_\rho]
\end{equation}
at every stopping time $\rho\le T$. Thus $u(M)$ is of class D. The increasing It\^o compensator has finite expectation, and subtraction leaves a local martingale of class D, hence a uniformly integrable martingale. Taking expectations in It\^o's formula proves \eqref{eq:entropygrowth}. Formula~\eqref{eq:affinetracecoefficient} and the martingale property give \eqref{eq:optimalaction}.

The terminal law of a competitor is supported on $D$. At every stopping time its state is the barycenter of an integrable conditional terminal law supported on this open convex set, and such a barycenter lies in $D$. Thus the process stays in $D$. The analogue of \eqref{eq:classD} holds for $u(N)$ because its terminal expectation is the same finite number. Localization and the same class-D argument therefore give
\begin{equation}\label{eq:competitorito}
 \E\int_0^T\tr(\sigma(N_t)^{-1}a_t)dt
 =2\bigl(\E u(M_T)-\E u(M_0)\bigr).
\end{equation}
For positive definite $S$ and positive semidefinite $A$,
\begin{equation}\label{eq:matrixdeficit}
 \tr(S^{-1}A)+\tr S-2\tr\sqrt A
 =\|S^{-1/2}A^{1/2}-S^{1/2}\|_{\mathrm{HS}}^2.
\end{equation}
Use $S=\sigma(N_t)$ and $A=a_t$, integrate, and combine \eqref{eq:competitorito} with \eqref{eq:entropygrowth}. The expectation of $\tr\sigma(N_t)=k+2b\cdot N_t$ is constant, so this gives \eqref{eq:actiondeficit}.

Equality in \eqref{eq:actiondeficit} forces $a_t^{1/2}=\sigma(N_t)$ almost everywhere. The competitor therefore solves the same martingale problem. Smoothness and local ellipticity on $D$, together with the explicit nonexplosive solution, give uniqueness in law.
\end{proof}

In the scalar geometric case, $u$ is a translated and rescaled version of $x\log x-x+1$. A positive square-integrable initial law can have $\E|\log M_0|=\infty$ while $\E u(M_0)<\infty$. Theorem~\ref{thm:optimality} consequently reaches beyond integrable-latent certificates.

\subsection{Every finite-spectrum model is optimal from every $L^2$ state law}
For the finite Poisson--Gaussian class we can remove the entropy hypothesis as well.

\begin{lemma}[Quadratic bound for the conjugate]\label{lem:quadraticconjugate}
Suppose
\begin{equation}\label{eq:finitepotential}
 K(z)=\delta\cdot z+\tfrac12z^{\mathsf T}Az+
       \sum_{j=1}^r\lambda_j(e^{\theta_j\cdot z}-1),
 \qquad\lambda_j>0,
\end{equation}
with $A\succeq0$ and full affine span. There is a constant $C$ such that
\[
 0\le K^*(x)\le C(1+|x|^2)
 \qquad(x\in\overline{\nabla K(\R^d)}).
\]
\end{lemma}
\begin{proof}
Put $S=\ran A$ and $w=x-\delta$. Proposition~\ref{prop:recession} gives
\[
 w\in S+\cone\{\theta_1,\ldots,\theta_r\}.
\]
There is a representation
\begin{equation}\label{eq:conicbound}
 w=q+\sum_j n_j\theta_j,
 \quad q\in S,\quad n_j\ge0,
 \quad |q|+\sum_jn_j\le C_0|w|.
\end{equation}
To prove this uniform bound, project to $S^\perp$. Conic Carath\'eodory reduction expresses the projection of $w$ using a linearly independent subset of the finitely many nonzero projected generators. There are only finitely many such subsets, and the inverses of their injective coefficient maps have a common finite norm bound. This bounds the sum of the nonnegative coefficients by a constant times $|w|$. The remaining vector $q$ lies in $S$ and satisfies the same type of bound.

For every $z$, \eqref{eq:conicbound} gives
\begin{align*}
 x\cdot z-K(z)
 &=q\cdot z-\tfrac12z^{\mathsf T}Az
   +\sum_j\{n_j\theta_j\cdot z-\lambda_j(e^{\theta_j\cdot z}-1)\}\\
 &\le\tfrac12q^{\mathsf T}A^\dagger q
   +\sum_j\{n_j\log(n_j/\lambda_j)-n_j+\lambda_j\}.
\end{align*}
Here $A^\dagger$ is the inverse on $S$ and zero on $S^\perp$, and $0\log0=0$. The scalar inequality is the convex conjugacy of the exponential function. Since $n\log(n/\lambda)-n+\lambda\le C_\lambda(1+n^2)$ for $n\ge0$, the last line is bounded by $C(1+|x|^2)$. Taking the supremum over $z$ proves the claim, including boundary points.
\end{proof}

\begin{corollary}[Unrestricted square-integrable starts]\label{cor:finiteoptimal}
Every autonomous Bass diffusion with finite spectral support is the unique martingale Benamou--Brenier optimizer between its endpoint laws on every finite horizon, for every square-integrable initial law supported on its state domain. No entropy or latent-moment assumption is required. The exact deficit \eqref{eq:actiondeficit} holds for every competitor.
\end{corollary}
\begin{proof}
Lemma~\ref{lem:quadraticconjugate} makes the hypothesis of Theorem~\ref{thm:optimality} automatic.
\end{proof}

In particular, this corollary applies to every model in Theorem~\ref{thm:maindiagonal}. It gives a direct variational realization of the complete affine-diagonal class, including initial states whose inverse mean coordinates have no first moment.

\section{When state square integrability makes conjugate entropy automatic}
\label{sec:automaticentropy}

The entropy hypothesis in the unrestricted matrix-control theorem has an exact
spectral criterion. The criterion involves the cone after quotienting by the
Gaussian directions. Positive mass on a projected ray means positive mass on
its entire inverse image; it does not require a spectral atom when Gaussian
directions are present.

Retain the full-span triplet $(\ell,A,\tau)$ and the drift sphere
$S_b=\{\theta:|\theta|^2=2b\cdot\theta\}$ of
Theorem~\ref{thm:mainbass}. Put $u=K^*$, $D=\nabla K(\R^d)$,
$S=\ran A$, $E=S^\perp$, and let $P$ be the orthogonal projection onto $E$.
Define the closed cone
\begin{equation}\label{eq:entropycone}
 \mathcal C=\overline{\cone\{P\theta:\theta\in\supp\tau\}}\subset E.
\end{equation}
The measure has no atom at zero. Every nonzero spectral frequency has
$P\theta\ne0$ and $b\cdot P\theta=|\theta|^2/2>0$.

\begin{theorem}[Exact automatic-entropy criterion]\label{thm:automaticentropy}
The following conditions are equivalent.
\begin{enumerate}[label=(\roman*)]
\item $\int_Du\,d\mu<\infty$ for every $\mu\in\cP_2(D)$.
\item There is a finite constant $L$ such that
\begin{equation}\label{eq:globalentropyquadratic}
 0\le u(x)\le L(1+|x|^2)\qquad(x\in\overline D).
\end{equation}
\item The spectral measure has finite total mass, the cone $\mathcal C$ is pointed
and polyhedral, and every extreme ray $r$ of $\mathcal C$ satisfies
\begin{equation}\label{eq:raymass}
 \tau\{\theta:P\theta\in r\setminus\{0\}\}>0.
\end{equation}
\end{enumerate}
For the Gaussian case $\tau=0$, the cone is $\{0\}$ and the ray condition
is empty. Whenever these conditions hold, the autonomous diffusion is the
unique optimizer from every square-integrable initial state law, even among
all square-integrable c\`adl\`ag endpoint competitors. Its exact action
deficit includes every singular continuous and jump contribution, as stated
in Theorem~\ref{thm:cadlagoptimality} below.

If the conditions fail, there is a law $\mu\in\cP_2(D)$ with infinite
conjugate entropy. In particular, this happens for every infinite-activity
model, irrespective of its first spectral moment.
\end{theorem}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.1,>=Stealth]
\begin{scope}
 \fill[Pale] (0,0)--(2.65,{2.65/sqrt(3)})--(2.65,{-2.65/sqrt(3)})--cycle;
 \draw[Ink!30] (1,0) circle (1);
 \draw[Ink!55,->] (0,0)--(2.65,{2.65/sqrt(3)});
 \draw[Ink!55,->] (0,0)--(2.65,{-2.65/sqrt(3)});
 \draw[Blue,very thick] (1.5,{-sqrt(3)/2})
       arc[start angle=-60,end angle=60,radius=1];
 \fill[Ink] (0,0) circle (1.2pt) node[left] {$0$};
 \fill[Ink] (1,0) circle (1.1pt) node[below] {$b=e_1$};
 \draw[Blue,thick,fill=white] (1.5,{sqrt(3)/2}) circle (2.3pt);
 \draw[Blue,thick,fill=white] (1.5,{-sqrt(3)/2}) circle (2.3pt);
 \node[above left] at (1.5,{sqrt(3)/2}) {$\theta_+$};
 \node[below left] at (1.5,{-sqrt(3)/2}) {$\theta_-$};
 \node at (2.38,0) {$\mathcal C$};
 \node[font=\small,align=center] at (1.25,1.9)
       {Continuous arc measure\\zero endpoint masses};
\end{scope}
\begin{scope}[xshift=5cm]
 \fill[Pale] (0,0)--(2.65,{2.65/sqrt(3)})--(2.65,{-2.65/sqrt(3)})--cycle;
 \draw[Ink!30] (1,0) circle (1);
 \draw[Ink!55,->] (0,0)--(2.65,{2.65/sqrt(3)});
 \draw[Ink!55,->] (0,0)--(2.65,{-2.65/sqrt(3)});
 \draw[Blue,very thick] (1.5,{-sqrt(3)/2})
       arc[start angle=-60,end angle=60,radius=1];
 \fill[Ink] (0,0) circle (1.2pt) node[left] {$0$};
 \fill[Ink] (1,0) circle (1.1pt) node[below] {$b=e_1$};
 \fill[Blue] (1.5,{sqrt(3)/2}) circle (2.8pt);
 \fill[Blue] (1.5,{-sqrt(3)/2}) circle (2.8pt);
 \node[above left] at (1.5,{sqrt(3)/2}) {$\theta_+$};
 \node[below left] at (1.5,{-sqrt(3)/2}) {$\theta_-$};
 \node at (2.38,0) {$\mathcal C$};
 \node[font=\small,align=center] at (1.25,1.9)
       {The same continuous arc\\positive atoms at both endpoints};
\end{scope}
\end{tikzpicture}
\caption{The extreme-ray condition for an infinite spectrum, with
$A=0$ and $b=e_1$. Take the pushforward of Lebesgue measure on
$[-\pi/3,\pi/3]$ under
$\theta(s)=(1+\cos s,\sin s)$, and choose the drift so that $\delta=0$.
Its state cone has the two extreme rays through
$\theta_\pm=(3/2,\pm\sqrt3/2)$. The endpoints belong to the spectral
support in both panels. With zero endpoint masses, some square-integrable
state laws have infinite conjugate entropy. Adding any positive atoms at
both endpoints makes the entropy finite for every square-integrable
state law and gives unique optimality against every c\`adl\`ag competitor.
The continuous part and the state cone are retained.}
\label{fig:extremerayentropy}
\end{figure}

The proof uses an entropy representation whose constraint includes the
Gaussian component. We include the closedness argument because finiteness
of a conjugate at a boundary point is essential in the necessity direction.

\Needspace{11\baselineskip}
\begin{lemma}[Finite-activity entropy representation]\label{lem:finiteactivityentropy}
Suppose $\tau$ is finite and put
\[
 \delta=\ell-\int\theta\,\tau(d\theta),\qquad
 \Phi(s)=s\log s-s+1\quad(s\ge0),
\]
where $0\log0=0$. Then
\begin{equation}\label{eq:entropyprimal}
 u(x)=\min_{\substack{q\in S,\ n\in L^1_+(\tau)\\
          q+\int\theta n(\theta)\tau(d\theta)=x-\delta}}
 \left\{\frac12q^{\mathsf T}A^\dagger q+
                  \int\Phi(n)\,d\tau\right\}.
\end{equation}
The minimum is attained whenever its value is finite. The infimum over an
empty feasible set is $+\infty$.
\end{lemma}
\begin{proof}
Write $I$ for the infimum on the right. On a finite measure space, a bound
on $\int\Phi(n)d\tau$ bounds $\|n\|_1$ and makes the densities uniformly
integrable, because $\Phi(s)/s\to\infty$. They are consequently relatively
weakly compact in $L^1(\tau)$. The quadratic term bounds $q$ in $S$, since
$A^\dagger$ is positive definite on that space. The frequencies are bounded,
so the mean constraint is continuous for these weak topologies. Convexity
and lower semicontinuity of the integral cost show that its sublevels are
closed. Thus each finite constrained infimum is attained. The same compactness
argument for a convergent sequence of right-hand sides proves that $I$ is
lower semicontinuous.

The function $I$ is proper and convex. Its conjugate is
\begin{align*}
 I^*(z)
 &=\delta\cdot z+
   \sup_{q\in S}\{z\cdot q-\tfrac12q^{\mathsf T}A^\dagger q\}
   +\sup_{n\ge0}\int\{n\theta\cdot z-\Phi(n)\}\,d\tau\\
 &=\delta\cdot z+\tfrac12z^{\mathsf T}Az+
                 \int(e^{\theta\cdot z}-1)\,\tau(d\theta)=K(z).
\end{align*}
The integral supremum is attained by $n(\theta)=e^{\theta\cdot z}$,
which is bounded on the spectral support. Biconjugacy gives $I=K^*$.
\end{proof}

\begin{lemma}[Every infinite-activity model exceeds quadratic entropy growth]
\label{lem:infiniteactivitysuperquadratic}
If $\tau(S_b\setminus\{0\})=\infty$, let
$x_R=\nabla K(-Rb)$ for $R>0$. Then
\begin{equation}\label{eq:universalentropyblowup}
 \frac{u(x_R)}{1+|x_R|^2}\longrightarrow\infty
 \qquad(R\longrightarrow\infty).
\end{equation}
\end{lemma}
\begin{proof}
Infinite activity implies $b\ne0$. Since $Ab=0$, set
$s_R(\theta)=R b\cdot\theta=R|\theta|^2/2$ to obtain
\begin{align}
 x_R&=\ell-\int\theta(1-e^{-s_R(\theta)})\,\tau(d\theta),
       \label{eq:normalmeanpath}\\
 U_R:=u(x_R)
 &=\int\bigl[1-(1+s_R(\theta))e^{-s_R(\theta)}\bigr]\,\tau(d\theta).
       \label{eq:normalentropypath}
\end{align}
For each fixed $R$, these expressions are finite by the spectral second
moment and bounded support. The integrand in \eqref{eq:normalentropypath}
increases to one at every nonzero frequency. Monotone convergence therefore
gives $U_R\to\infty$.

For $s\ge0$, the elementary inequality
\begin{equation}\label{eq:entropytailinequality}
 (1-e^{-s})^2\le2[1-(1+s)e^{-s}]
\end{equation}
is equivalent to $\sinh s\ge s$. Fix $\eta>0$ and split the integral in
\eqref{eq:normalmeanpath} at $|\theta|=\eta$. Its part with
$|\theta|>\eta$ is bounded independently of $R$. Cauchy--Schwarz and
\eqref{eq:entropytailinequality} bound the other part by
\[
 \left|\int_{|\theta|\le\eta}\theta(1-e^{-s_R})\,d\tau\right|^2
 \le2U_R\int_{|\theta|\le\eta}|\theta|^2\,d\tau.
\]
Divide the square of \eqref{eq:normalmeanpath} by $U_R$. The bounded
part vanishes as $R\to\infty$, and the limsup of the remaining expression
is at most a fixed numerical multiple of
$\int_{|\theta|\le\eta}|\theta|^2d\tau$. This tends to zero as
$\eta\downarrow0$. Hence $(1+|x_R|^2)/U_R\to0$, proving the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:automaticentropy}]
Condition (ii) implies (i). Conversely, suppose the ratio
$u(x)/(1+|x|^2)$ is unbounded on $D$. Choose $x_j\in D$ such that
$u(x_j)\ge j^3(1+|x_j|^2)$ and normalize the positive masses
\[
 p_j\ \propto\ \frac1{j^2(1+|x_j|^2)}.
\]
They define a probability in $\cP_2(D)$ with infinite $u$-integral.
Thus (i) bounds the ratio on $D$. Lower semicontinuity extends that bound
to $\overline D$, giving (ii). Lemma~\ref{lem:infiniteactivitysuperquadratic}
shows that either condition forces finite activity.

Assume (ii), so that $\tau$ is finite. The state-space formula is
\begin{equation}\label{eq:finiteactivitydomain}
 \overline D=\delta+S+\mathcal C.
\end{equation}
To see this directly, the law with cumulant $K$ is the convolution of
the constant $\delta$, a Gaussian with support $S$, and the compound
Poisson law with intensity $\tau$. The support of the latter is the
closure of the additive semigroup generated by $\supp\tau$, including
zero. Its closed convex hull is
$\overline{\cone(\supp\tau)}$: the convex hull of all nonnegative integer
combinations contains every nonnegative real combination. Hence the
closed convex support of the full law is
$\delta+\overline{S+\cone(\supp\tau)}$.

The closure of the gradient image of a finite cumulant equals its closed
convex support. Indeed, every gradient is an exponentially tilted mean
and lies in that support. In any direction $v$, the derivative of
$s\mapsto K(sv)$ increases as $s\to\infty$ to the support function in
direction $v$, possibly $+\infty$. Thus the two closed convex sets have
the same support function. Finally, projection onto $E$ identifies
$\overline{S+\cone(\supp\tau)}$ with $S+\mathcal C$, proving
\eqref{eq:finiteactivitydomain}. For every $w\in\mathcal C$, the point
$\delta+w$ belongs to $\overline D$ and has finite entropy.
Lemma~\ref{lem:finiteactivityentropy} therefore gives a nonnegative density
$n$ with
\[
 \int P\theta\,n(\theta)\,\tau(d\theta)=w.
\]
If $b\cdot w=0$, strict positivity of $b\cdot\theta$ at every nonzero
frequency forces $n=0$ almost everywhere, and then $w=0$. Consequently
\begin{equation}\label{eq:strictconeheight}
 \mathcal C\cap b^\perp=\{0\}.
\end{equation}
The cone is therefore pointed and the base
$B=\{w\in\mathcal C:b\cdot w=1\}$ is compact.

Let $r$ be an extreme ray and take its unit vector $w$. In any entropy
minimizer for $x=\delta+w$, the projected mean lies on $r$. Every projected
frequency lies in $\mathcal C$. Since $r$ is a face, the density must vanish outside
\[
 E_r=\{\theta:P\theta\in r\setminus\{0\}\}.
\]
For example, normalize the projected integral by the positive weight
$b\cdot P\theta$: its barycenter is an extreme point of the compact base
$B$, so the resulting probability measure is supported at that point.
Since $w\ne0$, the density has positive mass, proving \eqref{eq:raymass}.

It remains to prove finiteness of the set of extreme rays. Suppose it
contains distinct rays $r_j$. Their inverse images $E_{r_j}$ are disjoint,
so $\lambda_j:=\tau(E_{r_j})\to0$ along a subsequence. Put
$R_*=\sup_{\supp\tau}|P\theta|>0$. An entropy-minimizing density for
$x_j=\delta+w_j$, where $w_j$ is the unit vector on $r_j$, has total mass
$m_j\ge1/R_*$. Jensen's inequality gives
\[
 u(x_j)\ge m_j\log(m_j/\lambda_j)-m_j+\lambda_j.
\]
The right side tends to infinity uniformly over $m_j\ge1/R_*$ when
$\lambda_j\to0$. This contradicts \eqref{eq:globalentropyquadratic},
because the points $x_j$ are bounded. There are therefore finitely many
extreme rays. The compact-base theorem for finite-dimensional convex sets
shows that they generate $\mathcal C$, which is polyhedral. This proves (iii).

Conversely assume (iii), and enumerate the extreme rays as
$r_1,\ldots,r_m$. Put
\[
 E_j=\{\theta:P\theta\in r_j\setminus\{0\}\},\quad
 \lambda_j=\tau(E_j)>0,\quad
 v_j=\lambda_j^{-1}\int_{E_j}\theta\,\tau(d\theta).
\]
The projected vectors $Pv_j$ generate the respective rays. Jensen's
inequality, followed by $e^s-1\ge-1$ on the remaining spectral set, yields
\begin{equation}\label{eq:finitelowerpotential}
 K(z)\ge K_0(z)-\tau\Bigl(S_b\setminus\bigcup_jE_j\Bigr),\qquad
 K_0(z)=\delta\cdot z+\tfrac12z^{\mathsf T}Az+
                      \sum_j\lambda_j(e^{v_j\cdot z}-1).
\end{equation}
The finite family $S+\cone\{v_j\}$ equals $S+\mathcal C$, and its span is all of
$\R^d$. The conic representation argument in
Lemma~\ref{lem:quadraticconjugate} applies to $K_0$: every
$x-\delta\in S+\mathcal C$ has a representation
$q+\sum_jn_jv_j$ with $q\in S$, $n_j\ge0$, and
$|q|+\sum_jn_j\le C_0|x-\delta|$. Gaussian conjugacy and scalar
exponential conjugacy then give $K_0^*(x)\le C_1(1+|x|^2)$.
Conjugating \eqref{eq:finitelowerpotential} proves (ii) on
$\overline D=\delta+S+\mathcal C$.

Finally, under these equivalent conditions the initial entropy condition
in Theorem~\ref{thm:optimality} is automatic for every initial law in
$\cP_2(D)$. That theorem supplies unrestricted optimality, uniqueness and
its exact deficit identity for absolutely continuous martingales.
Theorem~\ref{thm:cadlagoptimality} extends the conclusion to all
c\`adl\`ag competitors.
\end{proof}

\begin{corollary}[Infinite spectra with unrestricted state laws]
\label{cor:finiteactivityquotient}
Finite spectral support in Corollary~\ref{cor:finiteoptimal} may be replaced
by condition (iii) of Theorem~\ref{thm:automaticentropy}. In particular, if
$b\ne0$ and $\ran A=b^\perp$, every finite-activity spectral measure has
unrestricted square-integrable-state optimality, including arbitrary
continuous or singular spectral measures.
\end{corollary}
\begin{proof}
The first assertion is part of the theorem. In the second assertion, the
quotient $E$ is one dimensional and every nonzero projected frequency lies
on its positive $b$-ray. That single ray has positive mass whenever the
jump measure is nonzero. The zero-jump case is Gaussian on its intrinsic
span.
\end{proof}

\subsection{The exact deficit against every c\`adl\`ag competitor}

For $x,y\in D$, write
\[
 \mathcal D_u(y,x)=u(y)-u(x)-\nabla u(x)\cdot(y-x).
\]
This Bregman divergence is nonnegative and vanishes precisely when $x=y$.
For a square-integrable c\`adl\`ag martingale $N$, let
\[
 d[N]^c_t=a_t\,dt+dC^{N,s}_t
\]
be the Lebesgue decomposition of its continuous quadratic variation.
Extend the action by $J(N)=\E\int_0^T\tr\sqrt{a_t}\,dt$.

\begin{theorem}[Complete c\`adl\`ag action deficit]
\label{thm:cadlagoptimality}
Let $M$ be the autonomous diffusion with $M_0\in L^2(D)$ and
$\E u(M_0)<\infty$. For every $T>0$ and every square-integrable
c\`adl\`ag martingale $N$ with the same two endpoint laws,
\begin{align}
 J(M)-J(N)
 &=\frac12\E\int_0^T
 \bigl\|\sigma(N_{t-})^{-1/2}a_t^{1/2}
                    -\sigma(N_{t-})^{1/2}\bigr\|_{\mathrm{HS}}^2dt
 \nonumber\\
 &\quad+\frac12\E\int_{(0,T]}
                 D^2u(N_{t-}):dC^{N,s}_t
       +\E\sum_{0<t\le T}\mathcal D_u(N_t,N_{t-}).
 \label{eq:cadlagdeficit}
\end{align}
All three terms are finite. Equality of the actions holds exactly when
$N$ has the path law of $M$. Consequently the conclusion holds from every
square-integrable initial law whenever the equivalent conditions of
Theorem~\ref{thm:automaticentropy} hold.
\end{theorem}
\begin{proof}
Theorem~\ref{thm:optimality} gives $\E u(M_T)<\infty$. Since $N$ is a
square-integrable martingale on the closed interval, it is uniformly
integrable and $N_t=\E[N_T\mid\mathcal F_t]$. At every stopping time
$\rho\le T$,
\[
 N_\rho=\E[N_T\mid\mathcal F_\rho].
\]
An integrable probability supported on an open convex set has its
barycenter in that set: a boundary barycenter would give a supporting
hyperplane whose strictly positive distance on the support has zero
expectation. Thus $N_\rho\in D$ almost surely. The optional section theorem
shows that every state of $N$ lies in $D$ outside one null set.

At every \emph{predictable} stopping time $\rho>0$, uniform integrability
and an announcing sequence give
\[
 N_{\rho-}=\E[N_T\mid\mathcal F_{\rho-}]\in D.
\]
The process $N_-$ is predictable, so the predictable section theorem shows
that all left limits also lie in $D$ outside one null set. The displayed
conditional-expectation identity is used only at predictable stopping
times. The range of a c\`adl\`ag path on a compact time interval, together
with its left limits, is compact. Hence the path can be localized in
compact subsets of $D$ for It\^o's formula.

Conditional Jensen gives
\[
 0\le u(N_\rho)\le\E[u(N_T)\mid\mathcal F_\rho],
 \qquad \rho\le T.
\]
Therefore $u(N)$ is a uniformly integrable convex submartingale of class D.
The localized It\^o formula reads
\[
 u(N_t)=u(N_0)+L_t+A_t,
\]
where $L$ is a local martingale and
\[
 A_t=\frac12\int_0^tD^2u(N_{s-}):d[N]^c_s
             +\sum_{0<s\le t}\mathcal D_u(N_s,N_{s-})
\]
is nonnegative and increasing. Extend the stopped processes constantly
after $T$ and take localizing times tending to infinity. The class-D
bound and Fatou's lemma give $\E A_T<\infty$. The family
$\{A_\rho:\rho\le T\}$ is then dominated by an integrable variable.
Consequently $L=u(N)-u(N_0)-A$ is a local martingale of class D and is
uniformly integrable. Taking expectations proves
\begin{align*}
 2\{\E u(N_T)-\E u(N_0)\}
 &=\E\int_0^T\tr(\sigma(N_{t-})^{-1}a_t)\,dt\\
 &\quad+\E\int_{(0,T]}D^2u(N_{t-}):dC^{N,s}_t
       +2\E\sum_{0<t\le T}\mathcal D_u(N_t,N_{t-}).
\end{align*}
The left side equals $T(k+2b\cdot\E M_0)$ by
\eqref{eq:entropygrowth}. The expectation of
$\tr\sigma(N_{t-})=k+2b\cdot N_{t-}$ equals
$k+2b\cdot\E M_0$ for Lebesgue-almost every $t$. The matrix completion
of squares \eqref{eq:matrixdeficit} now proves
\eqref{eq:cadlagdeficit}.

Every term in that identity is nonnegative. Its vanishing forces all
jumps to be zero by strict convexity of $u$, and forces $C^{N,s}=0$
because $D^2u$ is positive definite. The matrix-square term then gives
$a_t^{1/2}=\sigma(N_t)$ almost everywhere. The unique nonexplosive
martingale problem of Theorem~\ref{thm:mainbass} identifies the path law
with that of $M$. The converse is immediate.
\end{proof}

Theorem~\ref{thm:automaticentropy} characterizes when the conjugate-entropy verification
applies to \emph{all} square-integrable starts. Failure of its spectral
criterion does not assert failure of MBB optimality. For those models,
some initial laws lie outside that verification theorem, and optimality
against arbitrary matrix-valued controls for every such initial law is
still unresolved.

\section{Examples and the role of infinite activity}\label{sec:examples}

\subsection{The scalar class}
If $d=1$ and $b=0$, the potential is quadratic and the diffusion coefficient is constant. If $b\ne0$, then $S_b\setminus\{0\}=\{2b\}$ and $A=0$. Thus
\[
 f(z)=a+ce^{2bz},\qquad bc>0,
\]
and the process solves
\[
 dM_t=2b(M_t-a)\,dW_t.
\]
Its state space is the appropriate open half-line. This proves the complete scalar autonomous classification as arithmetic and shifted geometric Brownian motion. The finite-spectrum optimality corollary covers every square-integrable initial state on that half-line.

\subsection{A nonlinear two-dimensional cone diffusion}
Take $b=(1,0)$ and positive constants $a,c,d$. The potential
\begin{equation}\label{eq:coneK}
 v(z)=ae^{2z_1}+ce^{z_1+z_2}+de^{z_1-z_2}
\end{equation}
has frequencies $(2,0),(1,1),(1,-1)$ on $S_b$. Subtracting $v(0)$ makes it a cumulant. Write $u=e^{z_1+z_2}$ and $w=e^{z_1-z_2}$. Its gradient is
\begin{equation}\label{eq:conemap}
 x_1=2auw+cu+dw,\qquad x_2=cu-dw.
\end{equation}
Put $\kappa=cd/a$ and
\[
 s(x)=\sqrt{\kappa^2+x_2^2+2\kappa x_1}-\kappa.
\]
Elimination in \eqref{eq:conemap} gives
\[
 cu=\frac{s+x_2}{2},\qquad dw=\frac{s-x_2}{2}.
\]
These quantities are positive precisely when $x_1>|x_2|$, because then $s>|x_2|$. The inverse formulas recover positive $u,w$, then
\[
 z_1=\tfrac12\log(uw),\qquad z_2=\tfrac12\log(u/w).
\]
Thus the state domain is exactly the cone
\[
 D=\{(x_1,x_2):x_1>|x_2|\}.
\]
The symmetric coefficient is
\begin{equation}\label{eq:conesigma}
 \sigma(x)=\begin{pmatrix}2x_1-s(x)&x_2\\x_2&s(x)\end{pmatrix},
 \qquad\tr\sigma(x)=2x_1.
\end{equation}
In the positive coordinates, its determinant is
\[
 4auw(cu+dw)+4cd\,uw>0.
\]
The two diagonal entries are nonlinear functions of $x$. This explicitly separates affine trace variance from affine diagonal variance. The process has two Brownian coordinates and three exponential frequencies; it is not reduced to a coordinatewise arithmetic/geometric list.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Latex]
 \begin{scope}[x=1.3cm,y=1.2cm]
  \draw[->,gray] (-1.75,0)--(.7,0) node[right] {$z_1$};
  \draw[->,gray] (0,-1.25)--(0,1.3) node[above] {$z_2$};
  \foreach \z in {-1.4,-1,-.6,-.2,.2}{\draw[Teal] (\z,-1)--(\z,1);}
  \foreach \z in {-1,-.5,0,.5,1}{\draw[Blue] (-1.4,\z)--(.2,\z);}
  \node[Ink] at (-.7,-1.5) {Brownian coordinates};
 \end{scope}
 \draw[->,Ink,thick] (1.1,0)--(2.25,0) node[midway,above] {$\nabla v$};
 \begin{scope}[shift={(2.8,0)},x=.65cm,y=.48cm]
  \fill[Pale] (0,0)--(6.8,6.8)--(6.8,-6.8)--cycle;
  \draw[Coral,dashed] (0,0)--(6.8,6.8);
  \draw[Coral,dashed] (0,0)--(6.8,-6.8);
  \draw[->,gray] (0,0)--(7.2,0) node[right] {$x_1$};
  \draw[->,gray] (0,-4.5)--(0,4.5) node[above] {$x_2$};
  \begin{scope}
   \clip (0,-4.25) rectangle (6.8,4.25);
   \foreach \z in {-1.4,-1,-.6,-.2,.2}{
    \draw[Teal,domain=-1:1,samples=60,smooth,variable=\t]
      plot ({2*exp(2*\z)+exp(\z+\t)+exp(\z-\t)},
            {exp(\z+\t)-exp(\z-\t)});
   }
   \foreach \z in {-1,-.5,0,.5,1}{
    \draw[Blue,domain=-1.4:.2,samples=60,smooth,variable=\t]
      plot ({2*exp(2*\t)+exp(\t+\z)+exp(\t-\z)},
            {exp(\t+\z)-exp(\t-\z)});
   }
  \end{scope}
  \node[Ink] at (3.6,-4.9) {$D=\{x_1>|x_2|\}$};
 \end{scope}
\end{tikzpicture}
\caption{The exact gradient map for $a=c=d=1$. Vertical and horizontal Brownian-coordinate lines are transported to the corresponding curves in the state cone. The plotted grid covers a bounded coordinate window; the full gradient map covers the entire open cone. The dashed rays are inaccessible finite boundaries.}
\label{fig:cone}
\end{figure}

\subsection{An infinite-activity example}
Let $b=(1,0)$ and, for $n\ge1$, set
\[
 \theta_n^\pm=(1-\cos(1/n),\ \pm\sin(1/n)),
 \qquad\tau=\sum_{n\ge1}(\delta_{\theta_n^+}+\delta_{\theta_n^-}).
\]
Each frequency lies on $S_b$. The measure has infinite total mass and
\[
 \int|\theta|^2\tau(d\theta)
 =4\sum_{n\ge1}(1-\cos(1/n))<\infty,
 \qquad\int|\theta|\tau(d\theta)=\infty.
\]
The compensated potential with $A=0$ is finite on all of $\R^2$ and has positive definite Hessian, because its frequencies span the plane. It therefore defines an autonomous Bass diffusion with global strong $L^2$ dynamics. Its associated L\'evy law has infinite activity and infinite total jump variation, while its projection on $b$ has finite variation. The recession formula in Proposition~\ref{prop:recession} applies without a finite vector $\int\theta\tau(d\theta)$.

Theorem~\ref{thm:optimality} applies to this diffusion for every initial law with finite conjugate entropy. The unconditional $L^2$ optimality statement in Corollary~\ref{cor:finiteoptimal} is asserted for finite spectral support; the general structural and existence theorem itself covers the infinite-activity example without an entropy assumption.

\section{Stopping-time embeddings and scalar time changes}\label{sec:clockrigidity}

The affine trace of the diffusion coefficient determines an exact stopping-time invariant. This remains true for infinite spectral measures and for initial states with infinite convex-conjugate entropy. We first state the invariant and then use it to optimize over all scalar changes of time.

Retain the notation of Theorem~\ref{thm:mainbass}. Thus
\begin{equation}\label{eq:clockmodel}
 M_t=f(Z_t),\qquad Z_t=F(M_0)+W_t-bt,\qquad
 f=\nabla K,\quad F=f^{-1},
\end{equation}
and $\sigma= D^2K\circ F$ is positive definite on $D=f(\R^d)$. Put
\begin{equation}\label{eq:clocktrace}
 C(x)=\tr\sigma(x)=k+2b\cdot x>0,
 \qquad c_0=\E C(M_0).
\end{equation}
Throughout this section, $M_0\in L^2(D)$ and $W$ is independent of $M_0$. The observation filtration is generated by $M_0$, $W$ and an auxiliary random element independent of $(M_0,W)$, made available at time zero. Thus randomized stopping rules are allowed, while the spectral mark introduced below is unobserved. For the infinite-horizon change of measure we use the right-continuous canonical filtration before completion. Each stopped filtration can then be completed under the equivalent stopped laws.

\begin{theorem}[Stopping-time invariant]\label{thm:stoppingclock}
Fix $T>0$. Suppose that $\tau<\infty$ almost surely is a stopping time, the stopped martingale $(M_{t\wedge\tau})_{t\ge0}$ is uniformly integrable, and
\begin{equation}\label{eq:clockendpoint}
 \law(M_\tau)=\law(M_T).
\end{equation}
Then
\begin{equation}\label{eq:weightedclock}
 \E\int_0^\tau C(M_s)\,ds=T c_0.
\end{equation}
Equivalently, for the numeraire measure whose density process is $C(M_t)/c_0$, the stopping time is integrable and has expectation $T$. No integrability of $K^*(M_0)$, $F(M_0)$ or $|F(M_0)|^2$ is required.
\end{theorem}

\subsection{A finite spectral measure and a hidden signal}
Write $\tau_0$ for the L\'evy measure in this section, to distinguish it from the stopping time. The positive function
\begin{equation}\label{eq:numeraireh}
 h(z)=C(f(z))
     =\tr A+\int_{S_b\setminus\{0\}}|\theta|^2e^{\theta\cdot z}\,\tau_0(d\theta)
\end{equation}
is the Laplace transform of the finite measure
\begin{equation}\label{eq:markedmeasure}
 \rho(d\theta)=|\theta|^2\tau_0(d\theta)+\tr A\,\delta_0(d\theta).
\end{equation}
In particular, this construction requires only the spectral second moment, even when the L\'evy measure has infinite total mass and infinite first absolute moment. Define the probability kernel
\begin{equation}\label{eq:markedposterior}
 q_z(d\theta)=\frac{e^{\theta\cdot z}}{h(z)}\,\rho(d\theta).
\end{equation}

\begin{proposition}[Marked numeraire representation]\label{prop:markednumeraire}
There is a probability measure $\mathbb Q$ on the canonical observation space such that
\begin{equation}\label{eq:numerairedensity}
 \left.\frac{d\mathbb Q}{d\Pp}\right|_{\mathcal F_t}
 =\frac{C(M_t)}{c_0},\qquad t<\infty.
\end{equation}
It has the following extension by a hidden mark $\Theta\in S_b$. Conditional on $Z_0=z$, the mark has law $q_z$, and conditional on $(Z_0,\Theta)$,
\begin{equation}\label{eq:markedsignal}
 Z_t=Z_0+W_t^\Theta+(\Theta-b)t,
\end{equation}
where $W^\Theta$ is Brownian in the filtration enlarged by the mark. The observation posterior satisfies
\begin{equation}\label{eq:posteriorstopping}
 \mathbb Q(\Theta\in d\theta\mid\mathcal F_t)=q_{Z_t}(d\theta).
\end{equation}
The same formula holds at every $\mathbb Q$-almost surely finite stopping time. Writing
\begin{equation}\label{eq:innovationdrift}
 v_t=\E_{\mathbb Q}[\Theta\mid\mathcal F_t]=\nabla\log h(Z_t),
\end{equation}
the observation process has the decomposition
\begin{equation}\label{eq:innovation}
 dZ_t=dW_t^{\mathbb Q}+(v_t-b)dt,
 \qquad |v_t-b|\le |b|,\qquad b\cdot v_t\ge0.
\end{equation}
If $M^\tau$ is uniformly integrable and $\tau<\infty$ $\Pp$-almost surely, then $\tau<\infty$ $\mathbb Q$-almost surely and
\begin{equation}\label{eq:stoppeddensity}
 \left.\frac{d\mathbb Q}{d\Pp}\right|_{\mathcal F_\tau}
 =\frac{C(M_\tau)}{c_0}.
\end{equation}
\end{proposition}
\begin{proof}
The affine function $C(M_t)$ is a positive true martingale. Let $\alpha$ be the law of $Z_0$ under $\Pp$. Under $\mathbb Q$, first sample $Z_0$ with law $h(z)\alpha(dz)/c_0$, then sample $\Theta$ with law $q_{Z_0}$, and finally use \eqref{eq:markedsignal}; the auxiliary random element retains its independent law. This defines the marked process for all times.

For a fixed mark, Girsanov's formula gives the likelihood of drift $\Theta-b$ relative to drift $-b$ as
\[
 \exp\{\Theta\cdot(Z_t-Z_0)+t\,b\cdot\Theta-t|\Theta|^2/2\}
 =\exp\{\Theta\cdot(Z_t-Z_0)\},
\]
because $\Theta\in S_b$. Integrating against $q_{Z_0}$ proves \eqref{eq:numerairedensity}; Bayes' formula proves \eqref{eq:posteriorstopping}. The sphere identity also gives $|\Theta-b|=|b|$. Conditional expectation in \eqref{eq:markedsignal} yields \eqref{eq:innovation}, by the Brownian innovation decomposition. Equivalently, the local Girsanov drift is $\nabla\log h$; its boundedness makes the Brownian decomposition valid on every finite horizon.

The posterior formula holds at bounded stopping times by approximation with simple stopping times. It holds at an almost surely finite stopping time by taking the increasing stopped sigma-fields. For the final assertion, $C(M^{\tau})$ is uniformly integrable, so
\[
 \mathbb Q(\tau>n)
 =c_0^{-1}\E[C(M_n)\mathbf 1_{\{\tau>n\}}]
 =c_0^{-1}\E[C(M_{n\wedge\tau})\mathbf 1_{\{\tau>n\}}]
 \longrightarrow0.
\]
Optional sampling and uniform integrability then give \eqref{eq:stoppeddensity}.
\end{proof}

\subsection{Endpoint information and clock integrability}
The scalar integrability step below permits arbitrary initial laws in the inverse coordinate.

\begin{lemma}[Integrable differences with fixed marginals]\label{lem:crossingdifferences}
Let two probability laws on $\R$ admit a coupling $(U_*,V_*)$ with $\E|V_*-U_*|<\infty$. If another coupling $(U,V)$ of the same laws satisfies $\E(V-U)^+<\infty$, then $V-U\in L^1$ and
\[
 \E(V-U)=\E(V_*-U_*).
\]
Neither individual marginal is required to have a first moment.
\end{lemma}
\begin{proof}
For every coupling, Tonelli's theorem gives
\begin{align*}
 \E(V-U)^+&=\int_{\R}\Pp(U\le r<V)\,dr,\\
 \E(U-V)^+&=\int_{\R}\Pp(V\le r<U)\,dr.
\end{align*}
The difference of the two integrands is $F_U(r)-F_V(r)$, which depends only on the marginals. The reference coupling implies
\[
 \int_{\R}|F_U(r)-F_V(r)|\,dr\le\E|V_*-U_*|<\infty.
\]
Hence finiteness of the first crossing integral implies finiteness of the second, and subtracting the two integrals proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:stoppingclock}]
If $b=0$, the classification gives $M_t=M_0+AW_t$ with $A\succ0$. Uniform integrability and $M_\tau\in L^2$ imply $M_{t\wedge\tau}=\E[M_\tau\mid\mathcal F_{t\wedge\tau}]$, so the stopped martingale is bounded in $L^2$. The martingale isometry and \eqref{eq:clockendpoint} give
\[
 \tr(A^2)\E\tau
 =\E|M_\tau-M_0|^2
 =\E|M_T-M_0|^2=T\tr(A^2).
\]
Since $C=\tr A$ is constant, \eqref{eq:weightedclock} follows.

Assume now that $B=|b|>0$, and use Proposition~\ref{prop:markednumeraire}. The stopped density is strictly positive. The $\mathbb Q$-laws of $Z_\tau$ and $Z_T$ coincide, because their $\Pp$-laws after applying $f$ coincide and the density is the same function $C$ of the state. The posterior formula implies that the marked endpoint laws $(\Theta,Z_\tau)$ and $(\Theta,Z_T)$ coincide as well. We will first obtain two finite information increments from these endpoint laws; clock integrability will then follow.

\smallskip\noindent\emph{Information about the spectral mark.}
For a finite measurable partition $\Pi$ of $S_b$, let $q_z^\Pi$ denote its vector of cell probabilities and let $\mathcal H$ denote Shannon entropy. Its conditional information gain at $\tau$ is
\begin{equation}\label{eq:partitioninformation}
 I_{\mathbb Q}(\Pi(\Theta);\mathcal F_\tau\mid\mathcal F_0)
 =\E_{\mathbb Q}\mathcal H(q_{Z_0}^\Pi)
  -\E_{\mathbb Q}\mathcal H(q_{Z_\tau}^\Pi).
\end{equation}
Both entropies are bounded by the logarithm of the number of cells. The expression is therefore determined by the two endpoint laws and equals its deterministic-time value at $T$. Letting an increasing sequence of finite partitions generate the Borel sigma-field of $S_b$ gives
\begin{equation}\label{eq:informationequal}
 I_\tau:=I_{\mathbb Q}(\Theta;\mathcal F_\tau\mid\mathcal F_0)
 =I_{\mathbb Q}(\Theta;\mathcal F_T\mid\mathcal F_0)=:I_T.
\end{equation}

Here the Gaussian information identity of Duncan \cite{Duncan} has a direct stopped proof. The posterior likelihood ratio is
\[
 \log\frac{dq_{Z_t}}{dq_{Z_0}}(\Theta)
 =\Theta\cdot(Z_t-Z_0)-\log h(Z_t)+\log h(Z_0).
\]
In the filtration containing $\Theta$, It\^o's formula and
$\Delta h=2b\cdot\nabla h$ give
\begin{equation}\label{eq:posteriorlikelihoodito}
 d\log\frac{dq_{Z_t}}{dq_{Z_0}}(\Theta)
 =(\Theta-v_t)\cdot dW_t^\Theta
   +\tfrac12|\Theta-v_t|^2dt.
\end{equation}
The integrand is bounded, so taking expectations is justified at every bounded stopping time. At $\tau\wedge n$, the left side is the corresponding conditional mutual information. The increasing sigma-fields $\mathcal F_{\tau\wedge n}$ generate $\mathcal F_\tau$, and relative entropy increases to the relative entropy on their union. Monotone convergence therefore gives
\begin{equation}\label{eq:stoppedduncan}
 I_\tau=\tfrac12\E_{\mathbb Q}\int_0^\tau
 \bigl(\E_{\mathbb Q}[|\Theta|^2\mid\mathcal F_s]-|v_s|^2\bigr)\,ds.
\end{equation}
Since $|\Theta-b|=B$, the conditional variance in this integral is at most $B^2$. Applying the bounded-time identity at $T$ proves $I_\tau=I_T\le B^2T/2<\infty$.

\smallskip\noindent\emph{Entropy of the numeraire.}
Define $\Pp^0$ by $d\Pp^0/d\Pp=C(M_0)/c_0$. This changes only the initial distribution. Its initial law agrees with that of $\mathbb Q$, and the stopped likelihood is $C(M_\tau)/C(M_0)$. Because $C$ is affine and both state endpoints have second moments, $C|\log C|$ is integrable at both endpoints. Hence the stopped relative entropy is finite and equals
\begin{align}
 H_\tau
 &:=\operatorname{Ent}\bigl(\mathbb Q|_{\mathcal F_\tau}
                  \,\big|\,\Pp^0|_{\mathcal F_\tau}\bigr)\notag\\
 &=\E_{\mathbb Q}\log\frac{C(M_\tau)}{C(M_0)}\notag\\
 &=\frac{\E[C(M_\tau)\log C(M_\tau)]
          -\E[C(M_0)\log C(M_0)]}{c_0}.
 \label{eq:numeraireentropy}
\end{align}
For the initial term, the equality uses
$\E[C(M_\tau)\mid\mathcal F_0]=C(M_0)$. Formula~\eqref{eq:clockendpoint} gives $H_\tau=H_T$.

In the observation filtration,
\begin{equation}\label{eq:numerairelogito}
 d\log C(M_t)=v_t\cdot dW_t^{\mathbb Q}
                         +\tfrac12|v_t|^2dt.
\end{equation}
Since $|v_t|\le2B$, bounded stopping and then increasing stopped sigma-fields give the finite-entropy Girsanov identity
\begin{equation}\label{eq:stoppedgirsanov}
 H_\tau=\tfrac12\E_{\mathbb Q}\int_0^\tau|v_s|^2ds=H_T<\infty.
\end{equation}
This is the entropy identity of \cite[Theorem~2.4]{Leonard}; the preceding bounded-stop argument proves it directly in the present setting. In particular, it does not assume $\E_{\mathbb Q}\tau<\infty$.

Define the nondecreasing process $L_t=\int_0^t b\cdot v_s\,ds$. The sphere relation implies
$\E_{\mathbb Q}[|\Theta|^2\mid\mathcal F_s]=2b\cdot v_s$.
Adding \eqref{eq:stoppedduncan} and \eqref{eq:stoppedgirsanov} therefore yields
\begin{equation}\label{eq:driftinformation}
 \E_{\mathbb Q}L_\tau=I_\tau+H_\tau=I_T+H_T=\E_{\mathbb Q}L_T<\infty.
\end{equation}

\smallskip\noindent\emph{The unbounded clock.}
Project the inverse coordinate onto $b$:
\begin{equation}\label{eq:latentprojection}
 R_t=b\cdot(Z_t-Z_0)=b\cdot W_t^{\mathbb Q}-B^2t+L_t.
\end{equation}
The Brownian maximum
\[
 S=\sup_{t\ge0}\{b\cdot W_t^{\mathbb Q}-B^2t/2\}
\]
is integrable. For example, the exponential martingale with exponent
$b\cdot W_t^{\mathbb Q}-B^2t/2$ gives
$\mathbb Q(S>r)\le e^{-r}$ for $r\ge0$. Consequently,
\begin{equation}\label{eq:clockpathbound}
 R_\tau\le S-\tfrac12B^2\tau+L_\tau,
\end{equation}
and $(R_\tau)^+$ is integrable.

The fixed marginal laws of $b\cdot Z_0$ and $b\cdot Z_\tau$ admit the deterministic-$T$ coupling. Its increment is integrable because \eqref{eq:innovation} has bounded drift. Lemma~\ref{lem:crossingdifferences} therefore gives
\begin{equation}\label{eq:latentexpectation}
 R_\tau\in L^1(\mathbb Q),\qquad
 \E_{\mathbb Q}R_\tau=\E_{\mathbb Q}R_T.
\end{equation}
Rearranging \eqref{eq:clockpathbound} now shows
\[
 \tfrac12B^2\tau\le S+L_\tau-R_\tau,
\]
whose right side is integrable. Thus $\E_{\mathbb Q}\tau<\infty$. Brownian optional stopping in \eqref{eq:latentprojection} is now justified in $L^2$, and gives
\[
 \E_{\mathbb Q}R_\tau=-B^2\E_{\mathbb Q}\tau+\E_{\mathbb Q}L_\tau.
\]
Equations~\eqref{eq:driftinformation} and \eqref{eq:latentexpectation} identify the other two terms with their deterministic-$T$ values. Therefore $\E_{\mathbb Q}\tau=T$. Finally, Tonelli's theorem and \eqref{eq:numerairedensity} give
\[
 \E_{\mathbb Q}\tau
 =\int_0^\infty\mathbb Q(\tau>s)\,ds
 =c_0^{-1}\E\int_0^\tau C(M_s)\,ds.
\]
This proves \eqref{eq:weightedclock}.
\end{proof}

\subsection{The exact scalar-clock optimizer}
\begin{corollary}[Optimality under all scalar changes of time]\label{cor:scalarclockoptimal}
Assume the hypotheses of Theorem~\ref{thm:stoppingclock}, and fix a physical horizon $H>0$. Let $(A_t)_{0\le t\le H}$ be a continuous nondecreasing family of finite $(\mathcal F_s)$-stopping times, with $A_0=0$, $A_H=\tau$, and almost surely absolutely continuous paths. Suppose that its derivative $a_t=\dot A_t\ge0$ has a progressively measurable version for the time-changed filtration $\mathcal G_t=\mathcal F_{A_t}$. Then $N_t=M_{A_t}$ is a square-integrable $(\mathcal G_t)$-martingale, and
\begin{equation}\label{eq:scalarclockaction}
 J_H(N):=\E\int_0^H\tr\sqrt{\frac{d[N]_t}{dt}}\,dt
 \le c_0\sqrt{HT}.
\end{equation}
More precisely, the complete deficit is
\begin{equation}\label{eq:scalarclockdeficit}
 c_0\sqrt{HT}-J_H(N)
 =\frac{c_0}{2}\sqrt{\frac HT}\,
   \E_{\mathbb Q}\int_0^H
       \left(\sqrt{a_t}-\sqrt{\frac TH}\right)^2dt.
\end{equation}
Equality in \eqref{eq:scalarclockaction} holds if and only if $A_t=Tt/H$ for every $t\in[0,H]$, almost surely. Thus deterministic rescaling uniquely maximizes the action among all such scalar-clock embeddings of the endpoint law $\law(M_T)$.
\end{corollary}
\begin{proof}
The terminal law is square integrable. Uniform integrability of $M^\tau$ gives
$N_t=\E[M_\tau\mid\mathcal G_t]$, which proves the martingale and $L^2$ assertions. The bracket chain rule gives
\[
 \frac{d[N]_t}{dt}=a_t\sigma(N_t)^2.
\]
Since $\sigma$ is positive definite, its positive square root is $\sqrt{a_t}\sigma(N_t)$. The stopped density in \eqref{eq:stoppeddensity}, applied at $A_t\le\tau$, consequently yields
\[
 J_H(N)=\E\int_0^H\sqrt{a_t}\,C(N_t)\,dt
       =c_0\E_{\mathbb Q}\int_0^H\sqrt{a_t}\,dt.
\]
Cauchy--Schwarz on the product of $\mathbb Q$ and Lebesgue measure, followed by Theorem~\ref{thm:stoppingclock}, gives
\[
 J_H(N)\le c_0\sqrt{H\E_{\mathbb Q}\int_0^H a_tdt}
 =c_0\sqrt{H\E_{\mathbb Q}\tau}=c_0\sqrt{HT}.
\]
Expanding the square in \eqref{eq:scalarclockdeficit} and using $\E_{\mathbb Q}\int_0^H a_tdt=T$ proves the exact identity. Equality holds precisely when $a_t$ is the constant $T/H$ almost everywhere for $\mathbb Q\otimes dt$. The strictly positive stopped density transfers this assertion to $\Pp\otimes dt$. Absolute continuity and $A_0=0$ then give $A_t=Tt/H$ for every $t$, almost surely. This clock attains equality.
\end{proof}

The corollary permits arbitrary stopping rules within the scalar time-change class. For an arbitrary infinite spectrum and an initial law with infinite conjugate entropy, optimality against all matrix-valued volatility controls remains open. The unrestricted optimality statements in Section~\ref{sec:optimality} retain their stated hypotheses. The following example shows that this remaining question includes bounded initial laws.

\subsection{A bounded initial law with infinite conjugate entropy}
The entropy assumption in Theorem~\ref{thm:optimality} imposes an additional restriction for infinite spectral support. The following example also shows that the new stopping-time statement covers initial laws beyond that theorem.

\begin{proposition}[Infinite entropy at a finite state-space boundary]\label{prop:infiniteconjugateentropy}
There is a nondegenerate two-dimensional autonomous Bass diffusion and a bounded initial law $\mu\in\cP_2(D)$ such that
\[
 \int_D K^*(x)\,\mu(dx)=\infty.
\]
Its initial support has compact closure in $\R^2$, meeting $\partial D$. Theorem~\ref{thm:stoppingclock} and Corollary~\ref{cor:scalarclockoptimal} apply to this law.
\end{proposition}
\begin{proof}
Use the infinite-activity model in Section~\ref{sec:examples}, with $A=0$, $\ell=0$, $b=(1,0)$, and write
\[
 a_n=1-\cos(1/n),\qquad s_n=\sin(1/n).
\]
Its normalized cumulant is
\begin{equation}\label{eq:infinitepotentialclock}
 K(z)=\sum_{n\ge1}
 \bigl(e^{a_nz_1+s_nz_2}+e^{a_nz_1-s_nz_2}-2-2a_nz_1\bigr).
\end{equation}
Set $c_*=2\sum_n a_n<\infty$, $z_R=(-R,0)$ and $x_R=f(z_R)$. Symmetry gives $x_{R,2}=0$, and
\begin{align}
 \delta_R:=x_{R,1}+c_*&=2\sum_{n\ge1}a_ne^{-Ra_n},\label{eq:boundarydelta}\\
 u(x_R):=K^*(x_R)
 &=2\sum_{n\ge1}(1-e^{-Ra_n})-R\delta_R.
 \label{eq:boundaryconjugate}
\end{align}
The point $x_R$ lies in $D$, with $-c_*<x_{R,1}<0$. Moreover $D\subset\{x_1>-c_*\}$, so its limit $(-c_*,0)$ lies on the state-space boundary.

Since $a_n\sim1/(2n^2)$, Riemann sums at the scale $n=\sqrt R\,s$ give
\begin{align}
 \sqrt R\,\delta_R
 &\longrightarrow\int_0^\infty s^{-2}e^{-1/(2s^2)}ds
 =\sqrt{\pi/2},\label{eq:deltalim}\\
 R^{-1/2}\sum_{n\ge1}(1-e^{-Ra_n})
 &\longrightarrow\int_0^\infty(1-e^{-1/(2s^2)})ds
 =\sqrt{\pi/2}.
 \label{eq:sumlim}
\end{align}
For completeness, $c/n^2\le a_n\le C/n^2$ with positive constants $c,C$. On $\varepsilon\sqrt R\le n\le L\sqrt R$, these bounds and the asymptotic for $a_n$ give ordinary uniform Riemann-sum convergence. For the first sum, the contribution with $n<\varepsilon\sqrt R$ is bounded by the integral of a constant multiple of $s^{-2}e^{-c/s^2}$ near zero. For the second sum it is bounded by $\varepsilon$. In both sums, the contribution with $n>L\sqrt R$ is bounded by a constant times $L^{-1}$, using $1-e^{-r}\le r$. Letting first $R\to\infty$, then $\varepsilon\downarrow0$ and $L\uparrow\infty$, proves both limits. The first integral follows by the substitution $r=1/(\sqrt2s)$, and integration by parts identifies the second with the first.

Combining \eqref{eq:boundaryconjugate}--\eqref{eq:sumlim} gives the precise boundary growth
\begin{equation}\label{eq:conjugateblowup}
 u(x_R)\sim\sqrt{\pi/2}\,\sqrt R
 \sim\frac{\pi}{2\delta_R}.
\end{equation}
Now put
\[
 \mu=\sum_{j\ge1}\frac{6}{\pi^2j^2}\,\delta_{x_{j^4}}.
\]
The law is bounded and supported in $D$. Formula~\eqref{eq:conjugateblowup} gives $u(x_{j^4})\sim\sqrt{\pi/2}\,j^2$, so its conjugate entropy is infinite. Conditional Jensen also implies $\E u(M_t)=\infty$ for every $t\ge0$ under this initial law. Its state second moment remains finite by the global existence theorem.
\end{proof}

\section{Partial covariance observations and affine diagonal variance}\label{sec:diagonal}

The scalar trace theorem also classifies families when several specified linear observations of the covariance are affine. A positive definite combination of those observations supplies the scalar elliptic equation; the remaining observations cut out the spectral support by quadratic equations.

\begin{theorem}[Affine partial covariance observations]\label{thm:partialcovariance}
Let $Q_1,\ldots,Q_r$ be symmetric matrices, and suppose there are real coefficients $t_j$ such that $Q=\sum_jt_jQ_j\succ0$. A full-span natural exponential family satisfies
\begin{equation}\label{eq:partialcovariance}
 \tr(Q_jV(m))=c_j+\beta_j\cdot m\qquad(1\le j\le r)
\end{equation}
if and only if, after probability normalization, its cumulant has the compensated L\'evy form
\[
 K(z)=\ell\cdot z+\tfrac12z^{\mathsf T}Az+
       \int_E(e^{\theta\cdot z}-1-\theta\cdot z)\tau(d\theta),
\]
with a positive measure supported on
\begin{equation}\label{eq:quadrics}
 E=\bigcap_{j=1}^r
 \{\theta:\theta^{\mathsf T}Q_j\theta=\beta_j\cdot\theta\}
 \setminus\{0\},
\end{equation}
and
\begin{align}
 A&\succeq0,\qquad A\beta_j=0,\label{eq:partialgaussian}\\
 \tr(Q_jA)+\int\theta^{\mathsf T}Q_j\theta\,\tau(d\theta)
 &=c_j+\beta_j\cdot\ell.\label{eq:partialconstant}
\end{align}
The measure has a finite second moment and the covariance has full rank. The set $E$ is bounded, and the natural parameter domain is all of $\R^d$.
\end{theorem}
\begin{proof}
The indicated linear combination of \eqref{eq:partialcovariance} gives
\[
 \tr(QV(m))=c+\beta\cdot m,
 \qquad c=\sum_jt_jc_j,\quad\beta=\sum_jt_j\beta_j.
\]
The weighted version of Corollary~\ref{cor:nef} gives the entire L\'evy representation, with spectral support in the compact ellipsoid $\theta^{\mathsf T}Q\theta=\beta\cdot\theta$. In particular the measure has bounded support and finite second moment.

Differentiate the $j$th cumulant identity in the coordinate $z_l$. Using the spectral Hessian gives
\begin{equation}\label{eq:quadricderivative}
 \int\bigl(\theta^{\mathsf T}Q_j\theta-\beta_j\cdot\theta\bigr)
             \theta_l e^{\theta\cdot z}\tau(d\theta)
 =(A\beta_j)_l.
\end{equation}
The signed measure on the left is finite, since its density has order $|\theta|^2$ near zero and the support is bounded. Uniqueness of Laplace transforms identifies it with $(A\beta_j)_l\delta_0$. It has no atom at zero, so $A\beta_j=0$. For every nonzero $\theta$, at least one coordinate $\theta_l$ is nonzero. Equation~\eqref{eq:quadricderivative} therefore forces the $j$th quadric identity almost everywhere. Intersect over the finite collection of observations. Evaluation at zero gives \eqref{eq:partialconstant}.

Conversely, substitute the spectral conditions into the Hessian and gradient formulas. Their integral terms agree pointwise, the Gaussian linear terms vanish by \eqref{eq:partialgaussian}, and the constants agree by \eqref{eq:partialconstant}. This proves \eqref{eq:partialcovariance}.
\end{proof}

The theorem allows positive-dimensional intersections of the quadrics and infinite spectral activity. The affine-diagonal case has a finite intersection, which yields a stronger conclusion.

It is enough to impose the identities on a nonempty open patch of the mean domain. Their pullbacks are analytic identities for the cumulant on the connected natural parameter domain. Analytic continuation extends them throughout that domain before Theorem~\ref{thm:partialcovariance} is applied.

\subsection{The finite polynomial classification}
For \eqref{eq:diagonalintro}, take $Q_i=e_ie_i^{\mathsf T}$ and let $\beta_i$ be the $i$th row of $B$, viewed as a column vector. Their sum is the identity, so Theorem~\ref{thm:partialcovariance} applies. Its spectral equations are
\begin{equation}\label{eq:diagonalpolynomials}
 p_i(\theta)=\theta_i^2-\sum_jB_{ij}\theta_j=0,
 \qquad1\le i\le d.
\end{equation}

\begin{lemma}\label{lem:rootbound}
The common zero set of \eqref{eq:diagonalpolynomials} in $\C^d$ has at most $2^d$ distinct points. In particular its real zero set $E_B$ is finite.
\end{lemma}
\begin{proof}
Use any monomial order which first compares total degree. The leading monomial of $p_i$ is $\theta_i^2$. These leading monomials are pairwise relatively prime. Buchberger's product criterion therefore makes $p_1,\ldots,p_d$ a Gr\"obner basis. The standard monomials are exactly
\[
 \theta_1^{\varepsilon_1}\cdots\theta_d^{\varepsilon_d},
 \qquad\varepsilon_i\in\{0,1\}.
\]
Thus the quotient of $\C[\theta_1,\ldots,\theta_d]$ by the ideal generated by the $p_i$ has dimension $2^d$. Evaluation at distinct common zeros gives linearly independent functionals on this quotient, as can be seen by polynomial interpolation on any finite collection of distinct points. Hence the number of distinct zeros is at most $2^d$. This also proves that there can be no positive-dimensional component.
\end{proof}

Since zero is one of these roots, the L\'evy measure has at most $2^d-1$ nonzero atoms. It is finite. Write its masses as $\lambda_\theta$ and absorb the compensation into
\[
 \delta=\ell-\sum_\theta\lambda_\theta\theta.
\]
The representation becomes \eqref{eq:finiteintro}. The Gaussian conditions are $BA=0$, using symmetry of $A$. Comparison of constant terms gives $\diag A=c+B\delta$. Conversely these conditions and the root equations directly yield \eqref{eq:diagonalintro}. The covariance is
\[
 A+\sum_\theta\lambda_\theta\theta\theta^{\mathsf T},
\]
so positive definiteness is exactly full affine span. This proves Theorem~\ref{thm:maindiagonal}.

The bound is sharp. For $B=I_d$ and $c=0$, one has $E_B=\{0,1\}^d$. Assign a strictly positive Poisson intensity to every nonzero vertex. The resulting common-shock multivariate Poisson law has
\[
 K(z)=\sum_{\varnothing\ne S\subseteq\{1,\ldots,d\}}
 \lambda_S\left(e^{\sum_{i\in S}z_i}-1\right),
\]
and $\partial_i^2K=\partial_iK$ for every $i$. All $2^d-1$ nonzero directions occur.

\begin{corollary}[Finite-second-moment regression form]\label{cor:diagonalregression}
Let $Y\in L^2(\R^d)$. The coordinate regressions
\[
 \E[(Y_{1i}-Y_{2i})^2\mid Y_1+Y_2]
 =2c_i+\sum_jB_{ij}(Y_{1j}+Y_{2j}),\qquad1\le i\le d,
\]
hold if and only if
\[
 Y\ \stackrel{d}{=}\ \delta+G+
       \sum_{\theta\in E_B\setminus\{0\}}\theta N_\theta,
\]
where the summands are independent, $G\sim N(0,A)$, $N_\theta$ is Poisson with mean $\lambda_\theta\ge0$, and
\[
 A\succeq0,\qquad BA=0,\qquad\diag A=c+B\delta.
\]
No initial exponential-moment or affine-span hypothesis is needed. The same conclusion follows from the corresponding coordinate sample-variance regressions at any one fixed sample size $n\ge2$.
\end{corollary}
\begin{proof}
Summation gives the scalar total-variance regression, so Theorem~\ref{thm:analytic} supplies the entire cumulant and Theorem~\ref{thm:spectral} supplies its L\'evy representation. The coordinate identities then give \eqref{eq:diagonalpolynomials}, and the preceding proof applies without change. Conversely the displayed independent-sum law satisfies those cumulant equations, so uniqueness of Laplace transforms gives each regression. The finite-sample normalization follows from the coordinate version of \eqref{eq:characteristicvariance}.
\end{proof}

\subsection{Chachulska's three-dimensional system}
Section~5 of \cite{Chachulska} singles out
\begin{equation}\label{eq:chachulskaexample}
 \diag V(m)=(m_1,m_1,m_1+m_2).
\end{equation}
Here $c=0$ and
\[
 B=\begin{pmatrix}1&0&0\\1&0&0\\1&1&0\end{pmatrix}.
\]
The root equations give exactly
\[
 E_B=\{0,(1,1,\sqrt2),(1,1,-\sqrt2),(1,-1,0)\}.
\]
Indeed $\theta_1^2=\theta_1$ gives $\theta_1=0$ or $1$. The zero case forces all coordinates to vanish. In the other case $\theta_2=\pm1$, and the third equation gives the displayed alternatives.

The condition $BA=0$ gives $A=a e_3e_3^{\mathsf T}$ with $a\ge0$. The constant equation $\diag A=B\delta$ gives $\delta=(0,a,\delta_3)$. Therefore every law in this class is
\begin{equation}\label{eq:chachulskalaw}
 \left(
 N_++N_-+N_0,\quad
 N_++N_--N_0+a,\quad
 \sqrt2(N_+-N_-)+\sqrt a\,G+\delta_3
 \right),
\end{equation}
where $N_+,N_-,N_0$ are independent Poisson variables of arbitrary nonnegative intensities, $G$ is an independent standard normal variable, and the covariance is required to have full rank. This is a complete classification, including the permitted Gaussian direction and drift.

For a direct check, under any exponential tilt let the three Poisson means be $\lambda_+,\lambda_-,\lambda_0$. The mean vector has first two components
\[
 m_1=\lambda_++\lambda_-+\lambda_0,
 \qquad m_2=\lambda_++\lambda_--\lambda_0+a.
\]
The corresponding diagonal variances are
\[
 \lambda_++\lambda_-+\lambda_0,\quad
 \lambda_++\lambda_-+\lambda_0,\quad
 2(\lambda_++\lambda_-)+a,
\]
which are exactly \eqref{eq:chachulskaexample}. The associated autonomous Bass models are optimal from every square-integrable initial state law by Corollary~\ref{cor:finiteoptimal}.

\section{Sharp finite moment criteria}\label{sec:finitetest}

Arizmendi \cite[Theorems~1.3 and~4.2]{Arizmendi} gave a fourth-moment criterion for the Gaussian limit and a finite-moment convergence criterion for scalar infinitely divisible laws whose limiting L\'evy pair has finite spectral support. In the latter criterion the order is $2k+2$ for a spectral measure on $k$ points. For the vector laws of Theorem~\ref{thm:maindiagonal}, the common quadratic equations reduce the necessary order even when all $2^d-1$ jump directions occur. We first show how to detect those equations from moments of order at most four.

\subsection{Quadratic constraints on the L\'evy measure}
Write $\kappa_{i_1\ldots i_r}$ for joint cumulants and $\Sigma$ for the covariance of a random vector $Y$. Finite moments through the specified order suffice to define these cumulants using the characteristic function at zero. The moment and cumulant arrays through any fixed order determine each other by polynomial formulas. For a symmetric matrix $Q$ and $\beta\in\R^d$ put
\begin{equation}\label{eq:fourthresidual}
 D_Y(Q,\beta)=
 \sum_{i,j,k,l} Q_{ij}Q_{kl}\kappa_{ijkl}
 -2\sum_{i,j,k}Q_{ij}\beta_k\kappa_{ijk}
 +\beta^{\mathsf T}\Sigma\beta .
\end{equation}
This expression is related to multivariate inequalities between skewness and kurtosis \cite{Ogasawara}. Its zero set here has a direct interpretation.

\begin{lemma}[A fourth-order test]\label{lem:fourthresidual}
Let $Y$ be infinitely divisible with finite fourth moment, Gaussian covariance $A$ and L\'evy measure $\tau$. Then
\begin{equation}\label{eq:spectralresidual}
 D_Y(Q,\beta)=\beta^{\mathsf T}A\beta+
       \int(\theta^{\mathsf T}Q\theta-\beta\cdot\theta)^2\,\tau(d\theta).
\end{equation}
If $Q\succ0$, equality to zero characterizes the laws whose conditional total sample variance in the metric $Q$ is affine with slope $\beta$. The intercept is $\tr(Q\Sigma)-\beta\cdot\E Y$. For prescribed rows $\beta_i^{\mathsf T}$ of $B$, the coordinate regressions of Corollary~\ref{cor:diagonalregression} hold with $c=\diag\Sigma-B\E Y$ precisely when
\[
 D_Y(e_ie_i^{\mathsf T},\beta_i)=0\quad(1\le i\le d).
\]
\end{lemma}
\begin{proof}
The L\'evy--Khintchine formula gives
$\Sigma=A+\int\theta\theta^{\mathsf T}\,\tau(d\theta)$ and
$\kappa_{i_1\ldots i_r}=\int\theta_{i_1}\cdots\theta_{i_r}\,\tau(d\theta)$ for $r=3,4$. Indeed finite fourth moment makes the large jumps fourth integrable \cite{Sato}, and the integrands on the unit ball are bounded by $|\theta|^2$. Substitution gives \eqref{eq:spectralresidual}.

Vanishing is equivalent to $A\beta=0$ and the quadratic constraint $\theta^{\mathsf T}Q\theta=\beta\cdot\theta$ almost everywhere for $\tau$. When $Q\succ0$, this puts the jumps on a bounded ellipsoid. The cumulant is then finite on $\R^d$, and substitution gives the weighted trace equation, hence the conditional regression by Section~\ref{sec:analytic} after a linear change of coordinates. Conversely, that regression gives precisely these spectral constraints by Sections~\ref{sec:analytic}--\ref{sec:nef}. For the simultaneous coordinate equations the jumps belong to $E_B$ and $BA=0$. Corollary~\ref{cor:diagonalregression} gives the equivalence, including singular covariances.
\end{proof}

\subsection{Recovering the law}
Suppose $K$ is the cumulant of an affine-diagonal law $\law(Y)$ and $m=\nabla K(0)$. The equations
\begin{equation}\label{eq:diagrecursion}
 \partial_i^2 K=c_i+\sum_j B_{ij}\partial_j K
\end{equation}
hold everywhere. When $B,c$ are fixed, it suffices to know the squarefree cumulants, namely the derivatives at zero using each coordinate at most once. Indeed any derivative with a repeated index reduces by \eqref{eq:diagrecursion} to derivatives of strictly lower order and possibly a constant. Iteration gives all derivatives, and the Laplace transform near zero determines the law.

To recover coefficients from the first three orders, set $H_{ij}=\kappa_{iij}$. Differentiating \eqref{eq:diagrecursion} gives $H=B\Sigma$. With $\Sigma^\dagger$ the Moore--Penrose inverse, use
\[
 B_0=H\Sigma^\dagger,\qquad c_0=\diag\Sigma-B_0m.
\]
These solve the same equations even when $\Sigma$ is singular. In fact $B_0$ agrees with $B$ on $\ran\Sigma$. Every $v\in\ker\Sigma$ has $v\cdot Y=v\cdot m$ almost surely, so $\nabla K(z)-m\in\ran\Sigma$ for every tilt. This proves Theorem~\ref{thm:finitetest}\textup{(i)}, since all squarefree cumulants have order at most $d$.

Now let $Y$ be infinitely divisible with the same moments as $X$ through order $n_d$. The coordinate tests \eqref{eq:fourthresidual} vanish for $Y$ with the same rows as for $X$. Lemma~\ref{lem:fourthresidual} puts $Y$ in the affine-diagonal class. The preceding argument proves \textup{(ii)}.

\subsection{Convergence at the least even order}
Let $p=p_d$ and let $(Y_n)$ satisfy \textup{(iii)}. The even powers $\E|Y_n|^p$ converge to $\E|X|^p$ by the multinomial formula. Hence the laws are tight. Pass to a weakly convergent subsequence with limit law $\law(Y)$. Infinite divisibility is closed under weak convergence \cite{Sato}. Uniform boundedness of the $p$th moments gives convergence of every moment of order strictly below $p$, and lower semicontinuity gives $\E Y_i^4\le\liminf_n \E Y_{n,i}^4$ for each $i$.

Fix coefficients $B,c$ for $X$. In the coordinate test \eqref{eq:fourthresidual}, the only term of degree four in the underlying random vector is $\E Y_i^4$, with coefficient one. Thus
\[
 0\le D_Y(e_ie_i^{\mathsf T},\beta_i)
 \le\liminf_n D_{Y_n}(e_ie_i^{\mathsf T},\beta_i)=0.
\]
The limit has the same affine equations as $X$. Since $p\ge4$, each pure cumulant of order $p$ reduces by \eqref{eq:diagrecursion} to orders below $p$. Consequently $\E Y_i^p=\E X_i^p$ for every coordinate. Weak convergence along the subsequence and convergence of these even moments give uniform integrability of $|Y_{n,i}|^p$ by truncation. The bound $|y|^p\le d^{p/2-1}\sum_i|y_i|^p$ now gives convergence of all mixed moments of order $p$. Part \textup{(ii)} identifies the limit as $\law(X)$.

Every subsequence has this same weak limit along a further subsequence. Weak convergence and convergence of the $p$th absolute moments imply $W_p$ convergence, for example by applying uniform integrability in a Skorokhod representation. Only the subsequential limits need to be infinitely divisible.

This also proves \textup{(iii)} for row sums of $k_n\to\infty$ independent identically distributed vectors in each row. Indeed each summand has finite second moment by conditioning on the remaining sum. For a fixed $l\ge2$, divide row $n$ into $l$ blocks of length $\lfloor k_n/l\rfloor$ and a remainder. The remainder tends to zero in $L^2$ since each summand has mean and covariance $O(1/k_n)$. Along any convergent subsequence of sums, the block laws are tight by their second moments. On a further subsequence their common limit gives an $l$th convolution root of the limiting sum law. Since $l$ is arbitrary, this law is infinitely divisible.

\subsection{Sharpness and the odd-dimensional obstruction}
In dimensions one and two, a standard Gaussian vector and a vector of independent centered unit-rate Poisson variables have the same first two moment arrays. Both have affine diagonal variance. For any $d\le4$, replace the Poisson coordinates by independent differences of two independent Poisson variables of rate $1/2$ each. The resulting infinitely divisible vector agrees with the Gaussian through order three. Taking a constant sequence also proves the lower bound for convergence in these dimensions.

For $d\ge3$ and each nonempty $S\subseteq\{1,\ldots,d\}$ let $v_S$ be its indicator vector. Let $X$ be the sum of independent unit-rate Poisson variables in the directions $v_S$. Obtain $Y$ by changing the rates to $1+\varepsilon(-1)^{|S|}$ with $0<\varepsilon<1$. Both laws have full span and satisfy \eqref{eq:diagrecursion} with $B=I$ and $c=0$. For any nonempty list of indices with set of distinct entries $J$, the corresponding cumulants differ by
\[
 \kappa_{i_1\ldots i_r}(Y)-\kappa_{i_1\ldots i_r}(X)
 =\varepsilon\sum_{S\supseteq J}(-1)^{|S|}
 =\varepsilon(-1)^d\mathbf1_{\{J=\{1,\ldots,d\}\}}.
\]
Thus all orders below $d$ agree while the mixed cumulant using every coordinate once differs. This proves the remaining lower bounds for identification and, for even $d$, also for convergence.

Suppose $d\ge5$ is odd. To $Y$ add independent Poisson jumps in the directions
\[
 -(-1)^{|S|}R v_S,\qquad
 \text{each with rate }\varepsilon R^{-d},
 \qquad R\longrightarrow\infty .
\]
The resulting law is infinitely divisible and converges weakly to $\law(Y)$ since the total jump rate tends to zero. Each additional cumulant of order $r<d$ is $O(R^{r-d})$. At order $d$, oddness makes the additional tensor
\[
 -\varepsilon\sum_{S\ne\varnothing}(-1)^{|S|} v_S^{\otimes d},
\]
which cancels the entire order-$d$ difference. Thus all moments through order $d$ converge to those of $X$ while the weak limit differs. This proves the sharpness assertion in Theorem~\ref{thm:finitetest}.

\subsection{A quantitative bound for simple roots}
A real root $\theta\in E_B$ is simple if the derivative of
$P(\theta)=(\theta_i^2)_i-B\theta$ is invertible there. This includes every root in the Boolean example above.

\begin{proposition}\label{prop:simplemoment}
Suppose all real roots in $E_B$, including zero, are simple. Let $X$ have the law in Theorem~\ref{thm:maindiagonal} with this $B$. For any infinitely divisible $Y$ with a finite $p_d$th moment put
\[
 \delta=\max_{1\le|\alpha|\le p_d}|\kappa_\alpha(Y)-\kappa_\alpha(X)|,
\]
where $\kappa_\alpha$ is the cumulant with each index $i$ occurring $\alpha_i$ times. For $\delta\le1$ there is a constant depending only on $X,B$ such that
\[
 W_2(\law(Y),\law(X))\le C_{X,B}\delta^{1/4}.
\]
\end{proposition}
\begin{proof}
Write $p=p_d$, and let $A,\tau$ be the Gaussian covariance and L\'evy measure of $Y$. Simplicity at zero makes $B$ invertible, so $X$ has no Gaussian part. Summing \eqref{eq:spectralresidual} for the coordinate tests gives
\begin{equation}\label{eq:rootestimate}
 \tr A+\int |P(\theta)|^2\,\tau(d\theta)\le C\delta .
\end{equation}
Here and below $C$ can change and depends only on $X,B$. When $p>4$ the integral of $|\theta|^{p-4}|P(\theta)|^2$ is also at most $C\delta$. Indeed this is a polynomial integral of degrees $p-2$ through $p$, hence a linear combination of cumulants of $Y$ that vanishes for $X$. At infinity $|P(\theta)|\ge |\theta|^2/\sqrt d-\|B\|\,|\theta|$. Consequently for some fixed large $R$,
\begin{equation}\label{eq:jumpoutside}
 \int_{|\theta|>R}|\theta|^p\,\tau(d\theta)\le C\delta .
\end{equation}

Let $\pi(\theta)$ be a measurable nearest root in $E_B$. The local inverse theorem at each root, compactness away from the roots and the estimate at infinity imply
\[
 |\theta-\pi(\theta)|\le C|P(\theta)|\qquad(\theta\in\R^d).
\]
Project all jumps to $\pi(\theta)$, discard the Gaussian part and preserve the mean by compensation. The resulting variable $\widehat Y$ has a finite jump measure away from zero since $\pi$ vanishes on a neighborhood of zero. Coupling the two compensated integrals with the same Poisson random measure gives
\[
 \E|Y-\widehat Y|^2
 =\tr A+\int|\theta-\pi(\theta)|^2\,\tau(d\theta)\le C\delta.
\]
This is the $L^2$ isometry, first for jumps bounded away from zero and then by $L^2$ approximation.

For each monomial $\theta^\alpha$ of degree $2\le|\alpha|\le p$, its change under projection on $|\theta|\le R$ is at most $C|\theta|\,|\theta-\pi(\theta)|$ since $|\pi(\theta)|\le2|\theta|$. The integral is at most $C\sqrt\delta$ by Cauchy--Schwarz and the bounded covariance of $Y$. Outside that ball use \eqref{eq:jumpoutside}. Including the removed Gaussian term in degree two, the cumulants of $\widehat Y$ and $X$ of orders two through $p$ therefore differ by at most $C\sqrt\delta$.

Write $\widehat\lambda_\theta$ and $\lambda_\theta$ for their respective Poisson rates at the nonzero roots. The sums of each degree-one monomial against these rates also differ by at most $C\sqrt\delta$, since
\[
 B\sum_{\theta\ne0}\widehat\lambda_\theta\theta
 =\diag\Cov(\widehat Y)
\]
and the same identity holds for $X$. On $E_B$ every polynomial reduces to a linear combination of squarefree monomials by the root equations. Interpolate the indicator of each nonzero root on this finite set and reduce the polynomial in that way. Its constant term vanishes by evaluation at zero. Since $p\ge d$, we conclude that
$\sum_{\theta\ne0}|\widehat\lambda_\theta-\lambda_\theta|\le C\sqrt\delta$.
Couple the two sums using the common part of each rate and independent compensated residual jumps. Their squared transport cost is bounded by
\[
 |\E Y-\E X|^2+
 \sum_{\theta\ne0}|\theta|^2|\widehat\lambda_\theta-\lambda_\theta|
 \le C\sqrt\delta .
\]
The triangle inequality completes the proof.
\end{proof}

For sufficiently many moments we can remove one square root from this bound. Put
\[
 q_d=\max\{4,2\lceil(d+2)/2\rceil\}.
\]
For an integer $r\ge p_d$ let $\delta_r$ be the largest absolute difference of joint cumulants of orders one through $r$ between the two laws.

\begin{theorem}[Sharp exponents under simple roots]\label{thm:sharpstability}
Under the simple-root hypothesis of Proposition~\ref{prop:simplemoment}, for every infinitely divisible $Y$ having a finite $r$th moment and $\delta_r\le1$,
\[
 W_2(\law(Y),\law(X))\le C_{X,B}\delta_r^{\,a_d(r)},\qquad
 a_d(r)=
 \begin{cases}
  1/4,&p_d\le r<q_d,\\
  1/2,&r\ge q_d .
 \end{cases}
\]
For each $d,r$ the exponent is optimal even with the fixed target having unit Poisson rates on all nonzero Boolean vertices.
\end{theorem}
\begin{proof}
The first upper bound follows from Proposition~\ref{prop:simplemoment}. For the second, use the same projection coupling with $p=q_d$ and $\delta=\delta_r$. The derivations of \eqref{eq:rootestimate} and \eqref{eq:jumpoutside} apply unchanged since $p$ is even. We need an $O(\delta)$ bound on the projected rate errors.

For a nonzero root $a$, let $h$ be a squarefree polynomial equal to its indicator on $E_B$. Choose a vector of squarefree polynomials $L$ by interpolation on the same set, with
\[
 L(v)=DP(v)^{-\mathsf T}\nabla h(v)\qquad(v\in E_B).
\]
Then $g=h-L\cdot P$ has degree at most $d+2$, equals $h$ at the roots and has zero gradient there. In particular $g$ has no constant or linear term. Since $\tr A\le C\delta$, the cumulant formulas show
\[
 \left|\int g(\theta)\,\tau(d\theta)-\lambda_a\right|\le C\delta .
\]
Taylor's formula on the fixed ball bounds $|g(\theta)-g(\pi(\theta))|$ by $C|\theta-\pi(\theta)|^2$. Outside, use $d+2\le p$ and \eqref{eq:jumpoutside}. Thus
\[
 |\widehat\lambda_a-\lambda_a|\le C\delta .
\]
The same Poisson coupling as above gives the claimed exponent $1/2$.

To prove sharpness for $r\ge q_d$, decrease one rate of the Boolean target by $t\in(0,1/2)$. Then $\delta_r=t$. The probability of zero increases by at least $ct$ for a fixed $c>0$. Every other point of the target support has norm at least one, hence every coupling has squared cost at least $ct$.

The range $p_d\le r<q_d$ occurs only for $d\ge3$. For every nonempty $S\subseteq\{1,\dots,d\}$, perturb the unit rate and the jump at $v_S$ to
\[
 \lambda_S(t)=1+t(-1)^{|S|},\qquad
 v_S(t)=v_S+\tfrac t2(-1)^{|S\setminus\{1\}|}e_1 .
\]
Take the sum of independent Poisson variables with these rates and jump vectors and add a deterministic drift $b_t$ to keep the mean fixed. Then $|b_t|=O(t)$. The probability of no jump is
$\exp(-(2^d-1)+t)$, so the atom at $b_t$ exceeds the target mass at zero by at least $ct$. It follows that $W_2^2\ge c't$ for small $t$.

For a monomial $f(x)=x^\alpha$ of degree from two to $d+1$, the first derivative at zero of the corresponding cumulant in this perturbation is
\begin{equation}\label{eq:booleanvariation}
 \sum_{S\subseteq\{1,\ldots,d\}}(-1)^{|S|} f(v_S)
 +\tfrac12\sum_{S\subseteq\{1,\ldots,d\}}
        (-1)^{|S\setminus\{1\}|}\partial_1 f(v_S).
\end{equation}
Including the empty set costs nothing since $f(0)=\partial_1 f(0)=0$. If any of the last $d-1$ variables is absent, both sums cancel. If the first variable is absent, the first sum cancels and the second vanishes. Otherwise $\alpha_1$ is one or two. The first sum is $(-1)^d$. Summing the derivative over the two values of the first coordinate gives two in either case when the other coordinates are all one, and zero otherwise. The second term is therefore $(-1)^{d-1}$. We have proved $\delta_{d+1}=O(t^2)$, proving the lower bound on the modulus for $r\le d+1$.

The only remaining case is odd $d\ge3$ and $r=d+2$. Let $T$ be the derivative at zero of the order-$r$ cumulant tensor just constructed. Since $r$ is odd, write
\[
 -T=\sum_{j=1}^m a_j u_j^{\otimes r},\qquad a_j>0 .
\]
Indeed pure powers span the symmetric tensors by polarization, and a negative sign can be absorbed into $u_j$. Add independent Poisson jumps of size $u_j/t$ at rate $a_j t^{r+1}$. Their order-$r$ cumulant is $-tT$, and every lower cumulant is $O(t^2)$. The no-jump probability changes by at most $O(t^{r+1})$, leaving $W_2^2\ge c't$ after reducing the constant. Thus $\delta_r=O(t^2)$ also in this case. Any exponent above $1/4$ would contradict the lower bound as $t\downarrow0$.
\end{proof}

\section{Compatibility of consecutive Bass calibrations}\label{sec:compatibility}

The classification of autonomous coefficients addresses one structural restriction. A different question arises when two endpoint problems have been calibrated separately: when do their Markov concatenations come from one common Bass potential? The answer can be tested at the joining maps.

\begin{proposition}[Matching inverse coordinates]\label{prop:gluing}
Let two consecutive Bass segments of lengths $a,b>0$ have heat maps
\[
 f_t=P_{a-t}f_a,\quad 0\le t\le a,
 \qquad g_s=P_{b-s}g_b,\quad0\le s\le b.
\]
Assume their maps and first derivatives extend continuously to the join, and $f_a,g_0$ are diffeomorphisms from $\R^d$ onto the same open convex set $D$, with positive definite Jacobians. Assume the joining law has full support in $D$. Their Markov concatenation admits a single smooth nondegenerate Bass representation across the join if and only if
\begin{equation}\label{eq:matching}
 g_0^{-1}(x)=f_a^{-1}(x)+c\qquad(x\in D)
\end{equation}
for one constant $c$. Equivalently, the two symmetric diffusion matrices agree at the join.
\end{proposition}
\begin{proof}
Differentiating \eqref{eq:matching} shows that it is equivalent to equality of the inverse Jacobians, hence to
\[
 Df_a(f_a^{-1}(x))=Dg_0(g_0^{-1}(x)).
\]
Conversely this equality makes the inverse-coordinate difference constant on connected $D$.

If \eqref{eq:matching} holds, then $g_0(z+c)=f_a(z)$. Define
\[
 h_t=P_{a+b-t}(g_b(\,\cdot+c)).
\]
The heat semigroup identity gives $h_t=f_t$ for $t\le a$ and $h_{a+s}(z)=g_s(z+c)$. One Brownian coordinate therefore realizes both transition kernels, so the concatenation has the required common representation.

Conversely, a smooth common representation has a continuous instantaneous covariance at the join. The two one-sided covariances are the squares of the positive definite matrices displayed above. Their unique positive square roots agree. Full support and continuity extend this equality throughout $D$, giving \eqref{eq:matching}.
\end{proof}

Brownian time is fixed in this statement. A deterministic scalar time change introduces its corresponding scalar factor; arbitrary changes of time cannot be absorbed in a translation of the inverse coordinates.

\begin{corollary}[Gaussian marginal curves]\label{cor:gaussiancurve}
Let $\mu_t=N(m,\Sigma_t)$ be a continuous Gaussian peacock on $[0,T]$. It is the marginal curve of one ordinary stretched Brownian interpolation if and only if
\[
 \Sigma_t=\Sigma_0+tQ
\]
for a fixed positive semidefinite $Q$. It is a scalar deterministic time change of such an interpolation if and only if
\[
 \Sigma_t=\Sigma_0+\tau(t)Q
\]
for one fixed $Q\succeq0$ and one continuous nondecreasing scalar function $\tau$ with $\tau(0)=0$.
\end{corollary}
\begin{proof}
The Gaussian endpoint optimum is the independent Gaussian increment coupling, whose covariance is affine in Brownian time; see the exact covariance-rigidity theorem in \cite{CovarianceBass}. This proves both necessity and sufficiency. Equivalently, on a subinterval $[s,t]$ the positive diffusion matrix is the square root of $(\Sigma_t-\Sigma_s)/(t-s)$, and Proposition~\ref{prop:gluing} makes these matrices agree when the pieces form one common interpolation. Singular increments can be treated on their active subspace or by the direct independent-increment construction.
\end{proof}

For example, $\Sigma_t=I+\diag(t,t^2)$ has a continuous Gaussian Markov realization and analytic positive densities, while its covariance increments do not lie on one matrix ray. It therefore cannot be a scalar time change of one ordinary Bass interpolation. This is a compatibility obstruction for a common potential. General full-marginal Markov existence is a different problem, and higher-dimensional counterexamples are known \cite{PRS}.

\end{document}